\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftexversion\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,tabularx,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=red!65!black,citecolor=blue!75!black,urlcolor=green!45!black]{hyperref}
\hypersetup{pdftitle={Small coefficients and the ternary equality for the Almkvist--Zudilin numbers},pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}

\title[Small Almkvist--Zudilin coefficients]{Small coefficients and the ternary equality for the Almkvist--Zudilin numbers}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}
\date{December 25, 2026}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}
\begin{abstract}
For the Almkvist--Zudilin sequence $a_n$ we prove that there are at
most $O(1+\log\log(3X))$ positive indices $n\le X$ with $a_{3n}=a_n$.
A determinant estimate applies more generally to pairs of fixed dilations.
We determine the phase at the two dominant singularities and give a
uniform lower bound for $|a_l|$ for $10^7\le l\le3\cdot10^{10000000}$.
The only positive solution through $10^{10000000}$ is $n=1$.
For $X\ge10^{30}$ at most three solutions can lie in $[X,512X^3]$.
A binary congruence gives at most one solution with each prescribed
odd part, and we exclude every further solution with odd part below
$2^{20}$, without a bound on its power of two.
An exact shifted-coefficient valuation controls the effect of
varying a gap between two blocks. Every further solution must have
at least eight ones in its binary expansion and at least four runs
of ones. In addition, if $n=3^s m$ with $3\nmid m$, a companion
valuation result forces $3^{3^s}<4m$ for such a solution.
Lucas congruences at large primes show moreover that, for a further
solution $n$, the integers from $n-3\cdot10^6$ to $n-2$ are composite
and neither $n$ nor $n-1$ is the product of a prime and an integer
between $2$ and $3\cdot10^6$.
The unrestricted uniqueness statement remains a conjecture.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\section{The ternary equality}
For $n\ge0$ let
\begin{equation}\label{d:eq:Adelta-sum}
 a_n=A_\delta(n)=\sum_{0\le3j\le n}(-1)^j3^{n-3j}\frac{(n+j)!}{(n-3j)!(j!)^4}.
\end{equation}
The initial terms are $a_0=1$, $a_1=3$ and the recurrence is
\begin{equation}\label{d:eq:Adelta-rec}
 (n+1)^3a_{n+1}=(2n+1)(7n^2+7n+3)a_n-81n^3a_{n-1}\quad(n\ge1)
\end{equation}
in the normalization of \cite[\S1.1]{Gorodetsky2023}.
Set $D(n)=a_{3n}-a_n$ for $n\ge1$. We have $a_3=27-24=3$.
\begin{conjecture}\label{conj:ternary-unique}
The only positive integer satisfying $D(n)=0$ is $1$.
\end{conjecture}
Theorem~\ref{thm:deltadoublelogV} bounds the number of possible
solutions by using a determinant of integer points near an oscillating
phase. Theorem~\ref{thm:uniform-cubic-certificate} excludes every
further solution through $10^{10000000}$. Its proof uses a uniform error
estimate and a directed-rounding certificate for ordinary continued
fractions. The centered phase in Section~\ref{sec:four-point-gap}
also gives a gap between any four exceptional indices. Independently,
Section~\ref{sec:dyadic-all} studies the doubling increment by
a constant-term expansion. Two polynomial identities and one
finite transition on binomial sums propagate a congruence through
all binary heights. Ratios then separate even the initial odd index
from every higher one, as stated in Theorem~\ref{thm:dyadic-ratios}.
Corollary~\ref{cor:oddparts} uses the finite exclusion theorem only
for the bounded starting heights. None of these arguments assumes
Conjecture~\ref{conj:ternary-unique}. Section~\ref{sec:dyadic-families}
gives additional exclusions from runs of ones and separated binary
blocks. The companion paper \cite{CompanionBinary} also uses signed
cube configurations to determine binary valuations. Here the two
additional bits in \eqref{eq:dyadic-extra} distinguish multipliers
with the same valuation. The binary argument here is independent of that paper.
Theorem~\ref{thm:dyadic-shift} uses the symmetric square of a
second-order differential equation to separate the positions of
two blocks. Theorem~\ref{thm:six-ones} combines this separation
with a finite digit calculation for arbitrarily large odd parts.
Theorem~\ref{thm:seven-ones} refines this test across several
precisions to exclude every configuration with seven ones.
Section~\ref{sec:lucas} adds restrictions at large primes:
by Corollary~\ref{cor:lucas-gaps} none of the integers from
$n-3\cdot10^6$ to $n-2$ is prime for a further solution $n$.

\subsection*{Proof strategy and dependencies}
The recurrence has two uses. Over the complex numbers it gives
asymptotic expansions whose errors can be compared with rational
approximations to the phase. Over the $2$-adic integers it computes
the entries of finite tables. For the latter argument one must also
prove that a finite table covers every binary expansion under
consideration. We do this by shortening long runs, or by shortening
one gap at a time, before evaluating the entries.

\begin{center}
\begin{tikzpicture}[
 box/.style={draw,rounded corners=1.5pt,inner sep=4pt,align=center,
 text width=3.95cm,font=\footnotesize},
 edge/.style={-{Stealth[length=4pt]},thin},
 ext/.style={edge,blue!70!black,dashed}]
\node[box] (r) at (0,0) {Recurrence \eqref{d:eq:Adelta-rec}\\and determinant\\Theorem~\ref{thm:deltadoublelogV}};
\node[box] (p) at (0,-1.85) {Leading phase\\Theorem~\ref{thm:phase-convergents-R7}};
\node[box] (f) at (0,-3.8) {Finite exclusion\\Theorem~\ref{thm:uniform-cubic-certificate}};
\node[box] (g) at (0,-5.7) {Four-point gap\\Theorem~\ref{thm:four-point-gap}\\Corollary~\ref{cor:512}};
\node[box] (a) at (5,0) {Signed arrays \cite{Gorodetsky2023}\\Dwork congruences \cite{MVdyadic}};
\node[box] (d) at (5,-1.85) {Doubling increments\\Theorem~\ref{thm:dyadic-all}};
\node[box] (h) at (5,-3.8) {Separation of heights\\Theorem~\ref{thm:dyadic-ratios}\\Corollary~\ref{cor:dyadic-unique-height}};
\node[box] (o) at (5,-5.7) {Small odd parts\\Corollary~\ref{cor:oddparts}};
\node[box] (w) at (10,0) {Binary windows\\Proof of Theorem~\ref{thm:dyadic-repeat}};
\node[box] (l) at (10,-1.85) {Shortening runs\\Lemma~\ref{lem:run-cap}};
\node[box] (s) at (10,-3.8) {Separating blocks\\Theorem~\ref{thm:dyadic-shift}};
\node[box] (u) at (10,-5.7) {Digit exclusions\\Theorems~\ref{thm:six-ones} and~\ref{thm:seven-ones}};
\node[box] (n) at (5,-7.75) {Large primes\\Proposition~\ref{prop:lucas}\\Corollary~\ref{cor:lucas-gaps}};
\node[box] (m) at (10,-7.75) {Lucas congruences\\at every prime \cite{MVdyadic}};
\draw[edge] (r)--(p);
\draw[edge] (p)--(f);
\draw[edge] (p.west)--++(-.3,0)|-(g.west);
\draw[ext] (a)--(w);
\draw[ext] (a)--(d);
\draw[edge] (d)--(h);
\draw[edge] (d.west)--(2.55,-1.85)|-(o.west);
\draw[thin] (f.east)--(2.55,-3.8);
\draw[edge] (f)--(g);
\draw[edge] (h.north east)--(w.south west);
\draw[edge] (h)--(s);
\draw[edge] (w)--(l);
\draw[edge] (h.north east)--(l.south west);
\draw[edge] (l.east)--++(.3,0)|-(u.east);
\draw[edge] (s)--(u);
\draw[edge] (o)--(u);
\draw[edge] ([yshift=-2mm]f.east)--(2.3,-4.0)--(2.3,-6.85)-|(u.south);
\draw[edge] (2.3,-6.85)|-(n.west);
\draw[ext] (m)--(n);
\end{tikzpicture}
\end{center}
Solid arrows indicate an earlier calculation or result used in
the target argument. Dashed arrows indicate external inputs.
The phase calculation uses the asymptotic expansion from the
sparsity proof. The four-point argument uses the error estimate in the
proof of Theorem~\ref{thm:uniform-cubic-certificate}, and it does not
need the continued-fraction computation. Uses that already follow from a
chain of arrows are not always drawn separately. Section~\ref{sec:residual} uses
\cite[Theorem~5.5]{CompanionBinary} only for its additional ternary
restriction and returns to the phase estimate for a necessary
one-sided approximation.

\section{A sparsity bound}
\subsection{A double logarithmic bound for exceptionally small coefficients}
\label{sec:deltasmallvaluesV}
All logarithms of positive real numbers in this subsection are natural.

\begin{theorem}\label{thm:deltadoublelogV}
For every sufficiently large real $X$, at most five integers
$n\in[X,X^{3/2}]$ satisfy
\begin{equation}\label{eq:deltasmallheightV}
              |a_n|\le 9^n n^{-82}.
\end{equation}
In particular the number of these indices up to $X$ is
$O(1+\log\log(3X))$.
For any fixed integers $b>d\ge1$, and fixed real $C>0$, one has
\[
 \#\{1\le n\le X: |a_{bn}|\le C |a_{dn}|\}
                           =O_{b,d,C}(1+\log\log(3X)).
\]
This applies in particular to the exact zeros of $a_{3n}-a_n$.
\end{theorem}

\begin{proof}
\emph{The complex solutions at large index.}
Let $u_n=n^{3/2}a_n/9^n$, and put
$\rho=(7+4\sqrt{-2})/9$, with $\sqrt{-2}=i\sqrt2$.
Dividing \eqref{d:eq:Adelta-rec} by $9^{n+1}(n+1)^{3/2}$ gives, for $n\ge2$,
\[
 u_{n+1}=c(1/n)u_n-d(1/n)u_{n-1},\quad
 c(t)=\frac{(2+t)(7+7t+3t^2)}{9(1+t)^{3/2}},\qquad
 d(t)=(1-t^2)^{-3/2}.
\]
Both functions are analytic near zero, with
$c(0)=\rho+\bar\rho$, $d(0)=1$ and
$c'(0)=d'(0)=0$. For any positive integer $K$ construct
$P_K(t)=1+\sum_{j=1}^K b_jt^j$ with coefficients in
$\mathbb Q(\sqrt{-2})$ such that
\begin{equation}\label{eq:deltaphaseequationV}
 \rho P_K\!\left(\frac{t}{1+t}\right)-c(t)P_K(t)
       +\bar\rho d(t)P_K\!\left(\frac{t}{1-t}\right)
                                =O(t^{K+2}).
\end{equation}
The constant and linear coefficients vanish for $P_0=1$. If the
left side for $P_{j-1}$ has coefficient $h_j$ at $t^{j+1}$, adding
$b_jt^j$ leaves every lower coefficient unchanged and adds
$j(\bar\rho-\rho)b_j$ to that coefficient.
Thus $b_j=-h_j/[j(\bar\rho-\rho)]$ is uniquely prescribed.

Let $U_n$ be the matrix with columns
$(\rho^nP_K(1/n),\rho^{n-1}P_K(1/(n-1)))^{\mathsf t}$ and its
complex conjugate. Its determinant tends to $\rho-\bar\rho\ne0$,
and both $U_n$ and its inverse are bounded for large $n$.
For the recurrence matrix $T_n$ with rows $(c(1/n),-d(1/n))$
and $(1,0)$, equation~\eqref{eq:deltaphaseequationV} gives
\[
              U_{n+1}^{-1}T_n U_n=I+O(n^{-K-2}).
\]
The products of the matrices on the right converge to an invertible
matrix. Indeed their norms have bounded products by summability of
$n^{-K-2}$. The products of their inverses satisfy the same bound after
discarding finitely many initial terms. Telescoping the products moreover
bounds the error after the $n$th term by
$O(\sum_{m\ge n}m^{-K-2})=O(n^{-K-1})$. The recurrence matrices are
invertible for $n\ge2$, and $(u_2,u_1)$ is nonzero. Conjugation
exchanges the columns of $U_n$ while preserving the real solution.
It follows that for some complex number $\gamma\ne0$,
\begin{equation}\label{eq:deltaphaseapproxV}
     u_n=2\operatorname{Re}\{\gamma \rho^n P_K(1/n)\}
                                      +O(n^{-K-1}).
\end{equation}

Fix $K=80$ and define $c_j^*=[t^j]\operatorname{Im}(\log P_K(t))/\sqrt2$
for $1\le j\le K$, using the power series logarithm at $P_K(0)=1$.
The notation $\operatorname{Im}$ on a series means taking the
imaginary part of each coefficient. Put $z(t)=\sum_{j=1}^{80}c_j^*t^j$.
The five coefficients required below are
\begin{equation}\label{eq:deltaphasecoeffV}
 (c_1^*,c_2^*,c_3^*,c_4^*,c_5^*)=
 \left(-\frac{11}{64},\,\frac{11}{128},\,
 \frac{22007}{98304},\,-\frac{24823}{65536},\,
 -\frac{65369683}{41943040}\right).
\end{equation}
Here are explicit coefficient rules to reproduce the calculation.
Set $c_i=[t^i]c(t)$, $d_i=[t^i]d(t)$,
and $b_0=1$. The coefficient of $t^i$ in
$(t/(1\pm t))^j$ is $(\mp1)^{i-j}\binom{i-1}{j-1}$ for $i\ge j\ge1$;
when $j=0$ it equals $\mathbf 1_{i=0}$. Substituting in
\eqref{eq:deltaphaseequationV} gives the displayed recurrence for
$b_j$. For example $c_2=31/36$, $d_2=3/2$ and
$b_1=-3/4-11\sqrt{-2}/64$. For $j\ge1$, the log coefficient
$\ell_j=[t^j]\log P_K(t)$ is obtained by
$\ell_j=b_j-j^{-1}\sum_{i=1}^{j-1} i\ell_i b_{j-i}$, from
$P_K' = P_K(\log P_K)'$.
These two rules give \eqref{eq:deltaphasecoeffV} with $j=1,\ldots,5$.

\emph{Integer points near the phase curve.}
Choose real arguments $\theta,\phi$ of $\rho,\gamma$, respectively.
Under \eqref{eq:deltasmallheightV} we have
$|u_n|\le n^{-80-1/2}$. By \eqref{eq:deltaphaseapproxV} and the
fact that $|P_K(1/n)|$ is bounded away from zero,
$n\theta+\phi+\arg P_K(1/n)$ is within $O(n^{-80})$ of a number of
the form $\pi(k+1/2)$, $k\in\mathbb Z$. This follows by dividing
the real part by its amplitude and applying the inverse sine on a
fixed neighborhood of zero. The Taylor expansion of the logarithm
has error $O(n^{-81})$ after degree $80$. With
$\alpha=\theta/\pi,\ \beta=\phi/\pi-1/2$ the associated integer $k$ therefore satisfies
\begin{equation}\label{eq:deltaphaseintegerV}
       (\pi/\sqrt2)(k-\alpha n-\beta)=z(1/n)+O(n^{-80}).
\end{equation}

We verify a nonzero coefficient that prevents six such integer points
from lying on one conic. For brevity in this calculation let
$A=c_1^*$, $B=c_2^*$, $C_*=c_3^*$ and
\[
 C_1=B/A,\qquad C_2=(C_*-B^2/A)/A^2,\qquad
 H(t)=t^{-1}z(t)-A-C_1z(t)-C_2z(t)^2 .
\]
These are rational numbers and an ordinary polynomial, since $z(0)=0$.
The coefficient of $t^3$ in $H$ equals $c_4^*-C_1c_3^*-2C_2AB=0$,
and the coefficient of $t^4$ is
\begin{equation}\label{eq:deltaphaseobstructionV}
 c_5^*-C_1c_4^*-C_2(2AC_*+B^2)
                    =-\frac{1162165633}{1038090240}\ne0 .
\end{equation}
The constant and first two coefficients of $H$ vanish by construction.

Suppose now that there are six distinct such indices $n_i$ in
$[X,X^{3/2}]$. Form the integer matrix with rows
$(n_i^2,n_i,1,k_i,k_i^2,n_i k_i)$, and denote its determinant by
$J$. Replacing $k_i$ by
$v_i=(\pi/\sqrt2)(k_i-\alpha n_i-\beta)$ in the last three columns
multiplies $J$ by the fixed nonzero scalar $(\pi/\sqrt2)^4$.
This follows from the polynomial changes of basis on
$1,n,k,n^2,nk,k^2$. Now subtract $A+C_1v_i+C_2v_i^2$ from the last
column, row by row, through elementary column operations. Write
$t_i=1/n_i$. By \eqref{eq:deltaphaseintegerV}, the resulting rows
are approximated by
\begin{equation}\label{eq:deltaconictableV}
              (n_i^2,n_i,1,z(t_i),z(t_i)^2,H(t_i)).
\end{equation}
The first three entries are exact, the fourth and fifth have error
$O(X^{-80})$, and the sixth has error $O(X^{-80+3/2})$.
Every entry is $O(X^3)$. Multilinearity of the determinant therefore
makes its total approximation error $O(X^{-80+3/2+15})=O(X^{-63})$.
The column bounds of \eqref{eq:deltaconictableV} are respectively
$O(X^3),O(X^{3/2}),1,O(X^{-1}),O(X^{-2}),O(X^{-4})$.
Their product tends to zero. Thus $|J|<1$ for large $X$.

It remains to exclude $J=0$. Multiply row $i$ of the approximating
matrix \eqref{eq:deltaconictableV} by $t_i^2$. Its entries become
values at $t_i$ of six polynomials with respective lowest exponents
$0,1,2,3,4,6$ and nonzero leading coefficients by
\eqref{eq:deltaphaseobstructionV}. The determinant as a polynomial
in $t_1,\ldots,t_6$ is alternating, hence is divisible by the
Vandermonde polynomial $\prod_{i<j}(t_j-t_i)$. Its lowest homogeneous
term after that division is a nonzero constant times $\sum_i t_i$.
Indeed the determinant with exponents $0,1,2,3,4,6$ has quotient a
symmetric homogeneous polynomial of degree one; it is nonzero since its
monomial terms are distinct. All remaining homogeneous terms have degree
at least two, so their sum is $O((\max_i t_i)^2)$ uniformly for
$0<t_i\le X^{-1}$. Hence the absolute value of the quotient is
at least $c\max_i t_i$ with $c>0$ independent of the indices.
As $n_i$ are distinct integers, $|t_i-t_j|\ge X^{-3}$.
Undoing the row scaling now shows that the determinant of
\eqref{eq:deltaconictableV} has magnitude at least
$c X^{-45-3/2}$, since $t_i\ge X^{-3/2}$ and
$\prod_i t_i^{-2}\ge1$. This is larger than the approximation
error $O(X^{-63})$ for sufficiently large $X$. It follows that $J$
is a nonzero integer of magnitude less than one, a contradiction.

Choose a fixed sufficiently large $X_0$ and iterate
$X_{j+1}=X_j^{3/2}$. At most five indices occur in each resulting
interval, and $\log X_j=(3/2)^j\log X_0$. This yields the asserted
double logarithmic count. Finally \eqref{eq:deltaphaseapproxV}
bounds $|a_{dn}|$ by $O_d(9^{dn}n^{-3/2})$. For $b>d$, this is
at most $9^{bn}(bn)^{-82}/C$ for large $n$, giving the last statement.
\end{proof}

\section{The phase and a finite exclusion theorem}
\subsection{The exact complex phase and ordinary continued fractions}
\label{sec:phase-convergents-R7}
Put $\theta=\arg((7+4i\sqrt2)/9)$, $\alpha=\theta/\pi$, and
$\xi=\alpha+1/2$. These are real numbers, with $0<\theta<\pi/3$.
Baryshnikov, Melczer and Pemantle \cite[Theorem~2.8 and Eq.~(2.4)]{BMPR7lacuna}
computed the leading conjugate amplitudes for the signed diagonal
$(-1)^n a_n$. We give a univariate derivation of their phase and use it
to obtain a necessary continued fraction condition for exact zeros.
\begin{theorem}\label{thm:phase-convergents-R7}
For the coefficient $\gamma$ of \eqref{eq:deltaphaseapproxV}, take
$\beta_\infty=\arg(\gamma)/\pi-1/2$. Then
$\beta_\infty\equiv\alpha/2+1/4\pmod1$.
\end{theorem}
\begin{proof}
\emph{The generating series.}
Let $A(z)=\sum_{n\ge0}a_nz^n$. Writing $n=l+3k$ in \eqref{d:eq:Adelta-sum} and summing in $l$ gives
\[
 A(z)=\frac{1}{1-3z}H(u(z)),\qquad u(z)=\frac{-256z^3}{(1-3z)^4},
 \qquad H(u)=\sum_{k\ge0}\frac{(4k)!}{(k!)^4}\left(\frac{u}{256}\right)^k.
\]
Indeed the sum in $l$ uses
$\sum_{l\ge0}\binom{l+4k}{4k}(3z)^l=(1-3z)^{-4k-1}$.
Comparison of successive coefficients identifies $H$ with
$\,{}_3F_2(1/4,1/2,3/4;1,1;u)$. Clausen's identity
\cite[Eq.~16.12.2]{DLMFClausen} gives
$H(u)={}_2F_1(1/8,3/8;1;u)^2$ near zero.
At $u=1$, the Gauss connection formula
(\href{https://dlmf.nist.gov/15.8.E4}{DLMF 15.8.4}) gives the continuation
of the last hypergeometric function before squaring as
$h_0(1-u)+(1-u)^{1/2}h_1(1-u)$, with analytic factors satisfying
\[
 h_0(0)=\frac{\Gamma(1/2)}{\Gamma(7/8)\Gamma(5/8)},\qquad
 h_1(0)=\frac{\Gamma(-1/2)}{\Gamma(1/8)\Gamma(3/8)}.
\]
Both are real and nonzero, using the square root that is positive below one
on the real axis. Thus the coefficient of $(1-u)^{1/2}$ in $H$ is real
and nonzero.

Write $\rho=e^{i\theta}$ and $z_0=1/(9\rho)$. Direct multiplication gives
\[
 1-u(z)=\frac{(1+z)^2(1-z/z_0)(1-z/\overline z_0)}{(1-3z)^4}.
\]
On the radius $z=t z_0$, $0<t<1$, the continuous argument
of $u(z)$ equals $\pi-3\theta-4\arg(1-3t z_0)$. The last argument
is positive and strictly increasing since $\operatorname{Im}z_0<0$.
At $t=1$ the displayed expression is zero: it is a multiple of $2\pi$
by $u(z_0)=1$, lies below $\pi$, and is greater than $-2\pi$ since
$3\theta<\pi$ and $0<\arg(1-3z_0)<\pi/2$. Thus the radial path stays
in the upper half $u$-plane and reaches the branch given by the connection
formula. Conjugation handles the other radius.

Within a circle of radius strictly between $1/9$ and $1/3$, the
pulled-back equation admits analytic continuation away from the inverse
images of $0,1,\infty$ and the critical points of $u$.
The critical points apart from $z=0$ have $z=-1$ or a pole,
as follows by differentiating $u$. The only relevant points other than
the regular germ at zero are therefore $z_0,\overline z_0$.
Slit such a disc radially outward from both of those points. The germ
at zero extends single-valuedly there by continuation (a small loop
at zero has trivial monodromy on this germ). Near $z_0$ the leading
nonanalytic term is $C(1-z/z_0)^{1/2}$. Writing $b=2h_0(0)h_1(0)$,
its coefficient satisfies
\[
 C^2=b^2\frac{(1+z_0)^2(1-z_0/\overline z_0)}{(1-3z_0)^6}
     =b^2\frac{81\sqrt2}{16}(-i\rho).
\]
The second equality follows by substituting $z_0=(7-4i\sqrt2)/81$.
The next nonanalytic term is of order $(1-z/z_0)^{3/2}$ and the
expansion at $\overline z_0$ is conjugate.
The multiple-singularity transfer theorem
\cite[Theorem~VI.5]{FStransfer}
now gives
\[
 n^{3/2}a_n/9^n=
 2\operatorname{Re}\!\left(\frac C{\Gamma(-1/2)}\rho^n\right)+O(n^{-1}).
\]
In \eqref{eq:deltaphaseapproxV} the coefficient $\gamma$ must
therefore equal $C/\Gamma(-1/2)$: applying the leading asymptotics at
$n$ and $n+1$ yields a two-by-two system with determinant
$\bar\rho-\rho\ne0$ and uniformly bounded inverse after unit rotations.
Since $\Gamma(-1/2)$ is nonzero real, the displayed square of $C$
shows $\arg\gamma=\theta/2-\pi/4\pmod\pi$. Subtracting $1/2$ after
division by $\pi$ proves the phase identity.

\end{proof}
\subsection{A uniform lower bound from a cubic phase and a congruence restriction}
\label{sec:uniform-cubic-certificate}

The following argument uses only the exact leading phase, the recurrence
and two finite integer tests. In particular it does not require a
high-degree reference polynomial.

\begin{theorem}\label{thm:uniform-cubic-certificate}
For every integer $10^7\le l\le 3\cdot10^{10000000}$,
\[
       |a_l|>\frac{9^l}{10^8 l^{5/2}}.
\]
Consequently the only positive integer $n\le10^{10000000}$ satisfying
$a_{3n}=a_n$ is $n=1$.
\end{theorem}
\begin{proof}
Put $u_l=l^{3/2}a_l/9^l$, $w=i\sqrt2$,
$\rho=(7+4w)/9$, $\alpha=\arg(\rho)/\pi$ and $\xi=1/2+\alpha$.
The leading coefficient $\gamma$ in the generating-function part of
the proof of Theorem~\ref{thm:phase-convergents-R7} satisfies
\[
 \frac{\arg\gamma}{\pi}-\frac12\equiv
       \frac{\alpha}{2}+\frac14\pmod1,
 \qquad |\gamma|^2=\frac{81\sqrt2}{32\pi^3}.
\]
Indeed the reflection formula for $\Gamma$ gives
$2h_0(0)h_1(0)=-4\sin(\pi/8)\sin(3\pi/8)/\pi=-\sqrt2/\pi$.
Taking absolute values in the formula for $C^2$ there and dividing by
$|\Gamma(-1/2)|^2=4\pi$ gives the second identity. In particular
$1/4<|\gamma|<1$.

\smallskip\noindent\emph{A uniform approximation with explicit constants.}
Use
\[
 P(t)=1-\frac{48+11w}{64}t
       +\frac{415+880w}{4096}t^2
       +\frac{96880+36337w}{262144}t^3 .
\]
For clarity, multiplying the residual in
\eqref{eq:deltaphaseequationV} by $9(1+t)^{3/2}$ makes the
coefficient at degree $j+k$ on input $t^j$ equal to
\[
 C_{j,k}=9\rho\binom{3/2-j}{k}
       +9\bar\rho(-1)^k\binom{-3/2-j}{k}-e_k,
 \qquad (e_0,e_1,e_2,e_3)=(14,21,13,3)
\]
with $e_k=0$ for $k>3$. Here $C_{j,0}=0$ and $C_{j,1}=-8jw$.
Starting with $b_0=1$, the three successive sums
$\sum_{h<j}b_h C_{h,j+1-h}$ for $j=1,2,3$ are
\[
   \frac{11}4-6w,\qquad
   -\frac{55}8+\frac{415}{256}w,\qquad
   -\frac{109011}{16384}+\frac{18165}{2048}w .
\]
Dividing each by $8jw$ gives the displayed coefficients $b_j$
of $P$. Thus the original residual $F$ vanishes through degree four.
For $b_j=x_j+y_jw$ one has
$\sum_{j=1}^3(|x_j|+2|y_j|)/31^j<1/20$ by substitution.
On $|t|\le1/32$ the arguments $t,t/(1+t),t/(1-t)$ have modulus
at most $1/31$, and $|c(t)|,|d(t)|<2$ by their explicit formulas
in the proof of Theorem~\ref{thm:deltadoublelogV}. Consequently
$|P-1|<1/20$ on the argument disc, $|F|<6$ on $|t|\le1/32$,
and the maximum principle gives $|F(1/l)|\le6(32/l)^5$.

Let $U_l$ have columns
$(\rho^l P(1/l),\rho^{l-1}P(1/(l-1)))^{\mathsf t}$ and its conjugate.
For $l\ge10^7$,
$|\det U_l|\ge8\sqrt2/9-2(2/20+1/400)>1$, so
$\|U_l^{-1}\|_\infty<3$. The recurrence matrix $T_l$ with first row
$(c(1/l),-d(1/l))$ and second row $(1,0)$ therefore satisfies
\[
 \|U_{l+1}^{-1}T_lU_l-I\|_\infty\le50(32/l)^5 .
\]
Indeed only the first row of $T_lU_l-U_{l+1}$ is nonzero and each
entry is bounded by $6(32/l)^5$. The sum of the matrix bounds from
$l$ to infinity is at most
$\varepsilon_l=50(1+l/4)(32/l)^5$, by integration.
The limiting product differs from $I$ in norm by at most
$\exp(\varepsilon_l)-1<2\varepsilon_l$. Acting on
$U_l^{-1}(u_l,u_{l-1})^{\mathsf t}$ it gives the limiting coefficient
pair $(\gamma,\bar\gamma)^{\mathsf t}$, identified by the two
successive leading terms as in Theorem~\ref{thm:phase-convergents-R7}.
The inverse product differs from $I$ by at most
$2\varepsilon_l/(1-2\varepsilon_l)<3\varepsilon_l$. Multiplying by
the first row of $U_l$ yields
\[
 |u_l-2\operatorname{Re}(\gamma\rho^l P(1/l))|
    <7\varepsilon_l |\gamma|,\qquad |u_l|<3|\gamma|,
 \qquad 7l\varepsilon_l<10^{-11}.
\]
The last inequality follows at $10^7$ by substitution, and its
left-hand side decreases thereafter.

\smallskip\noindent\emph{A necessary approximation for any small coefficient.}
Write $f_l=\operatorname{Im}\log P(1/l)/\pi$, using the logarithm
vanishing at $t=0$. The first two coefficients of $\log P$ are
$b_1$ and $b_2-b_1^2/2$. Thus, with $s=-11\sqrt2/(64\pi)$,
\[
 f_l=s/l-s/(2l^2)+\eta_l,\qquad
 |\eta_l|\le\frac{(32/l)^3}{10(1-32/l)}<\frac{3300}{l^3}.
\]
Here $|\log P(t)|\le-\log(19/20)<1/10$ on $|t|\le1/32$, so
Cauchy's coefficient bounds sum to the displayed geometric tail.
If $|u_l|\le10^{-8}/l$, the exact phase and
$|\sin(\pi v)|\ge2\min_{k\in\mathbb Z}|v-k|$ give an integer $k$
with
\[
 \left|(l+1/2)\alpha+1/4+f_l-k\right|
 \le\frac{10^{-8}/(l|\gamma|)+7\varepsilon_l}{4(19/20)}
 <\frac{1.1\cdot10^{-8}}l .
\]
Set $q=2l+1$, $p=2k+l$, and $\kappa=-4s$.
Since $q\xi-p=2((l+1/2)\alpha+1/4-k)$ and
$-2q f_l=\kappa+s/l^2-2q \eta_l$, it follows that
\[
 |q(q\xi-p)-\kappa|
 <2q\frac{1.1\cdot10^{-8}}l+\frac{|s|}{l^2}
       +\frac{6600q}{l^3}<5\cdot10^{-8}.
\]

\smallskip\noindent\emph{The integer certificate.}
Let $E=10000000$, $S=2^{7E+200}$, $M=6\cdot10^E+1$,
$B=10^{15}$ and $K=309483733679005$.
Use $\xi=1/2+2\arcsin(1/3)/\pi$, since
$1-2(1/3)^2=7/9$ and $0<\arg\rho<\pi/2$.
With MPFR at $7E+320$ bits, round $1/3$, its arcsine and all increasing
operations downwards, using an upward bound on $\pi$ in the denominator.
Reverse the directions for the upper endpoint. Rounding the results
outward to the grid $S^{-1}\mathbb Z$ gives consecutive numerators
$A,A+1$. Applying the same directed operations to
$11\sqrt2/(16\pi)$ gives $K<B\kappa<K+1$. These checks and
$10^{18}M^2<S$ are integer comparisons in the verifier.
Replacing $\xi$ by $x=A/S$ changes $q(q\xi-p)$ by less than
$10^{-18}$ for $q\le M$. In particular
$0<q(qx-p)<1/2$. For $p/q=P/Q$ in lowest terms,
$0<x-P/Q<1/(2q^2)\le1/(2Q^2)$. By Legendre's criterion the fraction
is a convergent from below. Explicitly, write
$x=[0;\lambda_1,\lambda_2,\ldots]$ and initialize
$(P_{-1}^{*},Q_{-1}^{*})=(1,0)$ and $(P_0^{*},Q_0^{*})=(0,1)$. Use
\[
 (P_j^{*},Q_j^{*})=\lambda_j(P_{j-1}^{*},Q_{j-1}^{*})+(P_{j-2}^{*},Q_{j-2}^{*})
 \qquad(j\ge1)
\]
until $Q_j^{*}>M$. For the matching fraction $P_j^{*}/Q_j^{*}=p/q$, write $q=gQ_j^{*}$ with
$g\ge1$. Its positive Euclidean remainder $R_j=Q_j^{*}A-P_j^{*}S$ gives
\[
       q(qx-p)=g^2 Q_j^{*}R_j/S .
\]
For completeness, the signed remainders start with $-S,A$ for
indices $-1,0$ and follow the same recursion as the convergent
columns. Their signs alternate, so $R_j$ at even $j$ is precisely
the positive remainder produced by Euclidean division at that step.

\smallskip\noindent\emph{A congruence restriction on the multiplier.}
Keep the unreduced numerator $p=2k+l$ and denominator $q=2l+1$.
Write $P_j=P_j^*$ and $Q_j=Q_j^*$ in the next calculation. Since
$p=gP_j$ and $q=gQ_j$, both $g$ and $Q_j$ are odd. Moreover
\[
 gQ_j=2l+1\equiv 2p+1=2gP_j+1\equiv2P_j+1\pmod4 .
\]
Multiplication by $Q_j$ gives
\begin{equation}\label{eq:phase-parity}
 g\equiv h_j:=Q_j(1+2P_j)\pmod4 .
\end{equation}
Here $h_j$ denotes the representative in $\{1,3\}$. Thus at each even
$j$ only one progression has to be tested, and none applies when $Q_j$
is even. We use the same recurrence reduced modulo four to compute both
coordinates.

\smallskip\noindent\emph{Verification of the quotient list.}
For a positive integer $a$ set $T(a)=\left(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\right)$.
Let $\lambda_1,\ldots,\lambda_N$ be the proposed positive partial
quotients after the initial zero. A balanced product tree gives
\[
 W_N=T(\lambda_1)\cdots T(\lambda_N)
 =\begin{pmatrix}Q_N&Q_{N-1}\\P_N&P_{N-1}\end{pmatrix}.
\]
The equality follows by the convergent recurrence, starting at the
identity matrix. The check $W_N^{-1}(S,A)^{\mathsf t}=(u,v)^{\mathsf t}$
with $u>v>0$ proves that the whole list is correct. Indeed each
backward step sends $(u,v)$ to $(\lambda u+v,u)$, whose Euclidean
quotient is $\lambda$ and whose remainder is $v$. The inverse uses
integer arithmetic since $\det W_N=(-1)^N$. This check is independent
of the use of truncated inputs to propose blocks of digits. Removing
rightmost factors until $Q_{n-1}\le M<Q_n$ certifies the number $n$ of
convergents under the bound. The verifier checks that $N\ge n+47$.

\smallskip\noindent\emph{Enclosures using the two continued-fraction tails.}
For even $j<n$, let $b_j=Q_{j-1}/Q_j$ and
$t_j=[0;\lambda_{j+2},\lambda_{j+3},\ldots]$, with the finite tail
of $x$. Put $y=\lambda_{j+1}+t_j$. From
$x=(P_jy+P_{j-1})/(Q_jy+Q_{j-1})$ and
$P_{j-1}Q_j-P_jQ_{j-1}=1$ one obtains
\[
 q(qx-p)=\frac{g^2}{\lambda_{j+1}+b_j+t_j}.
\]
To enclose these quantities use $D=10^{13}$. If $L/D\le z\le U/D$,
then $1/(a+z)$ belongs to the interval with integer endpoints
\[
 \left\lfloor\frac{D^2}{aD+U}\right\rfloor,\qquad
 \left\lceil\frac{D^2}{aD+L}\right\rceil
\]
in units of $1/D$. For $b_j$ start at $b_0=0$ and apply this rule
with $\lambda_1,\ldots,\lambda_j$ in order. For $t_j$ start with the
unknown tail in $[0,1]$ and apply it with
$\lambda_{j+47},\lambda_{j+46},\ldots,\lambda_{j+2}$ in that order.
Write $L_j,U_j$ for the sums of the respective endpoint integers of
the two intervals, each increased by $D\lambda_{j+1}$. Thus
\[
 \frac{g^2 BD}{U_j}\le Bq(qx-p)\le\frac{g^2 BD}{L_j}.
\]
Put $r_j=\lfloor\sqrt{\lfloor KU_j/(BD)\rfloor}\rfloor$.
Let $v_-$ be the largest positive integer at most $r_j$ in the progression
\eqref{eq:phase-parity}, or zero if none exists. Let $v_+=v_-+4$ if
$v_->0$ and $v_+=h_j$ otherwise. Every admissible $g$ satisfies $g\le v_-$
or $g\ge v_+$. For these alternatives, respectively, the verifier tests
\[
 K-\left\lceil\frac{v_-^2BD}{L_j}\right\rceil,\qquad
 \left\lfloor\frac{v_+^2BD}{U_j}\right\rfloor-(K+1),
\]
omitting the first test if $v_-=0$. When positive, each number is a lower
bound on $B|q(qx-p)-\kappa|$ in its alternative. The test includes
all admissible multipliers, even those with $gQ_j>M$.
The partial quotients are checked to fit unsigned $32$-bit words.
Consequently $D\le L_j\le U_j\le(2^{32}+1)D$, $r_j<65536$
and $v_+<65540$. In particular $KU_j$ and $v_+^2BD$ are both
less than $2^{128}$. The only large products outside these word
bounds are evaluated using arbitrary-precision integers.
The following are the counts of all convergents under the bound, those
from below, and those from below with odd denominator. The last column
is the smallest of the tested bounds.
\[
\begin{array}{r|r|r|r|r}
 E & n & \text{below} & \text{eligible} & \text{minimum}\\ \hline
 400000 & 776482 & 388241 & 258823 & 10172537521\\
 5000000 & 9700566 & 4850283 & 3232679 & 117993082\\
 10000000 & 19406403 & 9703202 & 6468573 & 79250541\\
\end{array}
\]
Each row uses its own precision and denominator bound. For the last
row the minimum occurs at $j=10452514$, $g=1$ with the initial
zero indexed by $j=0$. The lower bound exceeds $5\cdot10^{-8}+10^{-18}$
after division by $B$. This contradicts the necessary approximation
even after allowing for replacement of $\xi$ by $x$ and proves the
all-index bound.

For $10^7\le n\le10^{10000000}$ we now have
$|a_{3n}|>9^{3n}/(10^8(3n)^{5/2})$ and
$|a_n|<3\cdot9^n/n^{3/2}$. The former is larger because
$9^{2n}>3^{7/2}10^8 n$ at $n=10^7$ and $9^{2n}/n$ is increasing.
For $1\le n\le10^7$ reduce the recurrence
\eqref{d:eq:Adelta-rec} modulo $2^{31}-1$, starting at $1,3$.
All divisors are cubes of positive integers at most $3\cdot10^7$,
so they are invertible modulo this prime. The ten million comparisons
give just the zero residue at $n=1$, where $a_1=a_3=3$ over the integers.
\end{proof}

The certificate only compares denominators up to $6\cdot10^{10000000}+1$.
It gives no upper bound on a possible larger zero.

\section{An effective four-point gap from the centered phase}
\label{sec:four-point-gap}
Using the exact phase from Theorem~\ref{thm:phase-convergents-R7}
lets us remove the odd-degree columns from the earlier conic
determinant. This gives a gap for \emph{any} four exceptional indices,
without a preliminary restriction on their ratios.

\begin{theorem}\label{thm:four-point-gap}
Let $10^{30}\le l_1<l_2<l_3<l_4$ be integers with
\[
 |a_{l_i}|\le 9^{l_i}l_i^{-15/2},\qquad q_i=2l_i+1\quad(1\le i\le4).
\]
Then
\[
 q_4> 2q_1^2q_2.
\]
If $3\mid l_i$ for every $i$, then $q_4>(39/10)q_1^2q_2$.
In particular at most three indices satisfying the size bound can
occur in $[X,X^3]$ for any $X\ge10^{30}$.
\end{theorem}
\begin{proof}
\emph{The centered expansion with explicit error.}
For a single index $l$ as above set $q=2l+1$, retain
$\xi=1/2+\theta/\pi$ and put $\kappa=11\sqrt2/(16\pi)$.
We first show that some integer $p$ satisfies
\begin{equation}\label{eq:four-centered}
 z=\frac{q(q\xi-p)}{\kappa}
 =1+\frac{R}{q^2}+\frac{S}{q^4}+e,\qquad
 R=-\frac{26231}{4224},\quad S=\frac{81706963}{450560},
 \qquad |e|<10^{17}q^{-5}.
\end{equation}
To keep the constants explicit we use $P_5$ from
\eqref{eq:deltaphaseequationV}. Its first three nonconstant coefficients
are those of the cubic used in Theorem~\ref{thm:uniform-cubic-certificate}.
With $w=i\sqrt2$, the next two, by the same coefficient rule, are
\[
 b_4=\frac{17434155}{33554432}-\frac{622713}{1048576}w,\qquad
 b_5=-\frac{324358617}{134217728}
      -\frac{2797875093}{2147483648}w .
\]
Writing $b_j=x_j+y_jw$ gives
$\sum_{j=1}^5(|x_j|+2|y_j|)/31^j<36/1000<1/20$.
Thus the same bounds on $|t|\le1/32$ apply to the residual in
\eqref{eq:deltaphaseequationV}: its modulus is less than six and
now its first seven coefficients vanish.
The maximum principle bounds it at $1/l$ by $6(32/l)^7$.
As in the proof of Theorem~\ref{thm:uniform-cubic-certificate},
the determinant lower bound for the two approximate solutions exceeds
one, the inverse norm is below three and the matrix error is at most
$50(32/l)^7$. Summation and inversion of the limiting matrix product give
\[
 \big|l^{3/2}a_l/9^l-2\operatorname{Re}(\gamma\rho^l P_5(1/l))\big|
 \le7|\gamma|\varepsilon_l',
 \qquad
 \varepsilon_l'=50(1+l/6)(32/l)^7<10^{12}l^{-6}.
\]
Here the leading coefficient $\gamma$ is unchanged, since both
approximations have leading polynomial coefficient one.

Put $\alpha=\theta/\pi$. Let $F(y)$ be the power series obtained by
taking the imaginary part of each coefficient of
$\log P_5(2y/(1-y))$ and dividing by $\pi$, using the branch with
constant term zero. At real $y=1/q$ this is
$\operatorname{Im}\log P_5(1/l)/\pi$.
The phase in Theorem~\ref{thm:phase-convergents-R7},
$1/4<|\gamma|$, $|P_5(1/l)|>19/20$, and
$|\sin(\pi v)|\ge2\min_{h\in\mathbb Z}|v-h|$ give an integer $k$ with
\[
 \left|(l+1/2)\alpha+1/4+F(1/q)-k\right|
 \le \frac{4l^{-6}+7\varepsilon_l'}{4(19/20)}
 <2\cdot10^{12}l^{-6}.
\]
For $|y|\le1/65$ we have $|2y/(1-y)|\le1/32$, hence
$|\log P_5(2y/(1-y))|\le-\log(19/20)<1/10$.
By Cauchy's estimate the tail of $F(1/q)$ after degree five is at most
$(65/q)^6/(10(1-65/q))<10^{10}q^{-6}$.
For $1\le j\le5$, the coefficient of $y^j$ in $F$ is
\[
 \frac{\sqrt2}{\pi}\sum_{i=1}^j
             2^i\binom{j-1}{i-1}c_i^*
\]
by expanding $(1-y)^{-i}$ and using \eqref{eq:deltaphasecoeffV};
truncating $P_K$ at degree five leaves these coefficients unchanged.
Substitution gives $(-\kappa/2)(1,0,R,0,S)$ in increasing order.
Set $p=2k+l$. Then $q\xi-p=2((l+1/2)\alpha+1/4-k)$.
The total error in \eqref{eq:four-centered} is bounded by
\[
 \frac{2q}{\kappa}\big(2\cdot10^{12}l^{-6}+10^{10}q^{-6}\big)
 <10^{17}q^{-5}
\]
since $q/l\le3$ and $0.30<\kappa<0.31$.

\emph{Separation first, then a nonzero determinant.}
For each $l_i$ take $p_i,z_i$ as in \eqref{eq:four-centered}.
We have $|z_i-1|<7/q_i^2$. For $i<j$ put $t=q_j/q_i>1$.
If $t\le7/2$, then
\[
 \left|(p_jq_i-p_iq_j)/\kappa-(t-1/t)\right|
       \le 7(t+1/t)/q_i^2<32/q_i^2 .
\]
Since $2/q_i\le t-1/t\le7/2-2/7$, the integer $p_jq_i-p_iq_j$
would lie strictly between zero and one. Thus $t>7/2$.

Put $u_i=q_i^2$ and let $J$ be the determinant with rows
$(q_i^2,1,p_i^2,q_ip_i)$. Replacing $p_i$ by
$v_i=(q_i\xi-p_i)/\kappa$ in these columns multiplies the absolute
determinant by $\kappa^{-3}$, since the last two columns undergo a
triangular linear change modulo the first. In these coordinates
$q_iv_i=z_i$ and $v_i^2=z_i^2/u_i$. Write
\[
 B=S-2R^2=\frac{1162165633}{11151360},\qquad
 W_i=\frac{z_i^2}{u_i},\qquad H_i=\frac{z_i-1-RW_i}{B}.
\]
Consequently $|J|=\kappa^3 B|\det(u_i,1,W_i,H_i)_{i=1}^4|$.

For clarity, the two new columns satisfy
\[
 |u_iW_i-1|<10^{-10},\qquad |u_i^2H_i-1|<10^{-10}.
\]
Indeed $|z_i^2-1|\le15/u_i$. Also
$|u_i^2(z_i-1-R/u_i)-S|<10^{17}/q_i\le10^{-13}$ by
\eqref{eq:four-centered}. Expanding
$z_i^2-1=2(z_i-1)+(z_i-1)^2$ therefore gives
$|u_i^2(W_i-1/u_i)-2R|<500/u_i$.
For the second column estimate we obtain
$(10^{-13}+500|R|/u_i)/B<10^{-10}$.

The comparison determinant with rows $(u_i,1,1/u_i,1/u_i^2)$ has
absolute value
\[
 T\prod_{i<j}(1-u_i/u_j),\qquad T=\frac{u_4}{u_1^2u_2}.
\]
This follows by multiplying each row by $u_i^2$ and factoring the
Vandermonde determinant. The product is at least
$(1-4/49)^6>1/2$ by separation. Every term in the permutation
expansion has modulus at most $T$, by pairing the exponents
$-2,-1,0,1$ with the $u_i$ in increasing order. The two column errors
change the determinant by at most
$24(2\cdot10^{-10}+10^{-20})T<10^{-8}T$. In particular it does
not vanish and
\[
 0<|J|\le\kappa^3 B(1+10^{-8})T<3.12\,T.
\]

Since every $q_i$ is odd, replacing $q_i^2$ by $q_i^2-1$ supplies a
factor eight, and replacing $p_i^2$ by $p_i^2-q_ip_i$ supplies a
factor two. Thus $16\mid J$. When every $l_i$ is divisible by three,
$q_i\equiv1\bmod 6$, so $24\mid q_i^2-1$ and $48\mid J$.
Using $T=q_4^2/(q_1^4q_2^2)$ gives the two stated inequalities since
$16/3.12>4$ and $48/3.12>(39/10)^2$. Finally
$2(2X+1)^3>2X^3+1$, which proves the interval assertion.
\end{proof}

\begin{corollary}\label{cor:512}
For each real $X\ge10^{30}$, at most three integers $n$ in
$[X,512X^3]$ satisfy $a_{3n}=a_n$.
\end{corollary}
\begin{proof}
For a solution in this range take $l=3n$. The upper estimate in
the proof of Theorem~\ref{thm:uniform-cubic-certificate} gives
$|a_l|=|a_n|<3\cdot9^n n^{-3/2}<9^{3n}(3n)^{-15/2}$.
For the last inequality, $9^{2n}>3^{17/2}n^6$ holds already at
$n=100$ and $9^{2n}/n^6$ is increasing thereafter.
For four such solutions put $q_i=6n_i+1$ in increasing order.
Retain the factor $1-u_1/u_2$ in the upper estimate of the
Vandermonde product above. With $t=q_2/q_1>7/2$, this gives
\[
 48\le|J|<3.12(1-t^{-2}+10^{-8})\frac{q_4^2}{q_1^4 q_2^2},
 \qquad
 q_4>\frac{39}{10}q_1^3\frac{t}{\sqrt{1-t^{-2}+10^{-8}}}.
\]
The derivative of the last factor has the sign of
$1+10^{-8}-2/t^2$, positive on $[7/2,\infty)$. Squaring gives
$(36\cdot(39/10)\cdot(7/2))^2>
512^2(1-4/49+10^{-8})$. Hence
$q_4>(512/36)(6X+1)^3>6\cdot512X^3+1$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:lambda-four-point}
Let $\lambda>1$ be the real root of $\lambda^3=\lambda+2$.
For any real $Y\ge10^{30}$ such that $1$ is the only positive
solution of $D(n)=0$ through $Y$, and every $X\ge Y$,
\[
 \#\{1<n\le X:D(n)=0\}
 \le 3+\left\lfloor
 \frac{\log(\log(6X+1)/\log(6Y+1))}{\log\lambda}
 \right\rfloor .
\]
In particular the bound applies with $Y$ equal to the endpoint of
Theorem~\ref{thm:uniform-cubic-certificate}. For fixed $b>d\ge1$
and $C>0$ the number of $n\le X$ with $|a_{bn}|\le C|a_{dn}|$
is at most $(\log\log X)/\log\lambda+O_{b,d,C}(1)$ as $X\to\infty$.
\end{corollary}
\begin{proof}
For a zero above $Y$, $|a_{3n}|=|a_n|<3\cdot9^n n^{-3/2}$
by Theorem~\ref{thm:uniform-cubic-certificate} and its proof.
This is smaller than $9^{3n}(3n)^{-15/2}$ since
$9^{2n}>3^{17/2}n^6$ at $10^{30}$ and $9^{2n}/n^6$ increases
thereafter. List the zeros above $Y$ in increasing order $n_j$ and
put $L_j=\log(6n_j+1)$. Theorem~\ref{thm:four-point-gap} gives
$L_{j+3}>2L_j+L_{j+1}$. The inequality
$L_j\ge\lambda^{j-3}\log(6Y+1)$ holds for $j=1,2,3$ whenever
these terms exist. It propagates by induction using
$\lambda^3=\lambda+2$. Solving for $j$ proves the first assertion.
For the last one, \eqref{eq:deltaphaseapproxV} shows that
$C|a_{dn}|\le 9^{bn}(bn)^{-15/2}$ once $n$ is sufficiently large.
Apply the same induction to $\log(2bn_j+1)$ past that threshold.
\end{proof}

\section{Separation along binary dilations}\label{sec:dyadic-all}
Here $v=v_2$ with $v(0)=+\infty$, and congruences between rational numbers
with odd denominators take place in $\mathbb Z_2$. We prove a uniform
separation result by reducing three normalized combinatorial sums to
fixed finite tables. Equality of two consecutive tables as functions of the remaining digits permits induction to every height.

\begin{theorem}\label{thm:dyadic-all}
For each odd $m\ge1$ and $j\ge2$,
\begin{equation}\label{eq:dyadic-extra}
 \frac{a_{2^j m}-a_{2^{j-1}m}}{2^{3j-1}}\equiv 5+2m\pmod8 .
\end{equation}
For $1\le i<j$ one has
\begin{equation}\label{eq:dyadic-all}
 v\big(D(2^jm)-D(2^im)\big)=3i+4 .
\end{equation}
Thus at most one even positive solution of $a_{3n}=a_n$ has a given
odd part. For every fixed odd $m$, the valuations $v(D(2^i m))$
are eventually either constant and finite or exactly $3i+4$.
\end{theorem}

We first set up a cube expansion. For $n\ge1$ use $4$ by $4$
nonnegative integer arrays $X$ with zero diagonal and every row and
column sum equal to $n$. Define
\[
 W_n(X)=\frac{(n!)^4}{\prod_{i\ne j}x_{ij}!},\qquad
 \sigma(X)=\prod_{i\ne j}\sigma_{ij}^{x_{ij}},\qquad
 (\sigma_{ij})=\begin{pmatrix}
 0&1&-1&1\\1&0&1&1\\1&1&0&-1\\-1&1&1&0
 \end{pmatrix}.
\]
By the Laurent polynomial for $(\delta)$ in
\cite[Proposition~3.3]{Gorodetsky2023},
$a_n=\sum_X W_n(X)\sigma(X)$. Indeed, expanding the four row
factors $\sum_{j\ne i}\sigma_{ij}z_j$ to power $n$ and extracting
$\prod_j z_j^n$ gives exactly this sum. After $z_4=1$ it is the
constant term of the $n$th power of
\[
 (z_2-z_3+1)(z_1+z_3+1)(z_1+z_2-1)(-z_1+z_2+z_3)/(z_1z_2z_3).
\]
The missing fourth column condition follows by total degree.
The unsigned weight is also the product of the column multinomials.
Marking an entry $x$ in a row multiplies its multinomial by $x/n$
and yields an integer by decrementing that entry and the margin.
The same rule applies in a column. In particular entries marked in
distinct columns can be used simultaneously.

For even $n$, regard the positions of odd entries as edges of the
bipartite graph on the rows and columns. Their degrees are zero or
two, so they form disjoint cycles. With two active rows the support
is one of the six squares. With three active rows the omitted row and
column uniquely determine a six-cycle, since the missing positions
in the remaining $3$ by $3$ array form a permutation containing all
the forbidden diagonal positions. Call it aligned if the omitted
labels agree. The four aligned and twelve unaligned supports are
each transitive under simultaneous permutations, as are the squares.
All square signs are negative. On an aligned six-cycle the sign is
negative, and on an unaligned one it is positive. For instance these
last two products are obtained by omitting $(1,1)$ and $(1,2)$,
respectively. To see invariance, the quotients of permuted and original
signs have product one around every square. The six squares span the
cycle space, since the graph is the cube and any five faces are
independent in its five-dimensional cycle space over $\mathbb F_2$.
Indeed an edge belongs to two faces and the dual graph is connected.
Write $F(n)$ and $B(n)$ for the unsigned sums over arrays with
one \emph{prescribed} square or one prescribed unaligned six-cycle,
respectively. A support with $h$ active rows has each weight divisible
by $2^{h v(n)}$, by marking an odd entry in each active row.

\subsection{Reduction of the doubling increment}
For a row with entries $A,B,C$ summing to $n$ put
$\epsilon=(-1)^{AB+BC+CA}$ and let $1+u$ be $\epsilon$ times the ratio
of its doubled to its original multinomial. Write $\sum_{\rm cyc}$ for
the three cyclic orders of $A,B,C$. Set
\[
 J(A,B,C)=-n(AB+BC+CA)+ABC+
 2\sum_{\rm cyc}BC(n-A)\,{\bf1}_{\,4\mid A,\ B,C\ {\rm odd}}.
\]
Define $L(n)=n^{-3}\sum_X W_n(X)J(x_{12},x_{13},x_{14})$.
This is integral by marking entries in different columns.

\begin{lemma}\label{lem:dyadic-row}
For $s=v(n)\ge5$, $u\in4\mathbb Z_2$ and
\[
 W_n(X)\big(u-2J(A,B,C)\big)\in 2^{3s+3}\mathbb Z_2 .
\]
In particular $v(W_n(X)u)\ge3s+1$.
\end{lemma}
\begin{proof}
For all integers $k$ use the definitions
\[
 G(0)=1,\qquad G(k+1)=(2k+1)G(k),\qquad
 H(k)=(-1)^{k(k-1)/2}G(k).
\]
Then $H(-k)=H(k)^{-1}$, by pairing the
negative factors, and
$R(x,y)=H(x+y)/(H(x)H(y))$ is the signed doubling ratio for
$\binom{x+y}{x}$ with sign $(-1)^{xy}$ for nonnegative $x,y$.
It is symmetric in $x,y,-x-y$, and negating the triple inverts it.

For even $x,y$ we claim
\[
 R(x,y)-1\equiv -2xy(x+y)\pmod{8xy(x+y)\mathbb Z_2},
\]
with equality to zero when a factor vanishes. Otherwise we may take
$x>0$, $v(x)=v(x+y)=b\ge1$, $v(y)>b$, by the triple symmetries.
Indeed inversion negates the linear term to the stated precision.
Pairing opposite ends of the product gives
\[
 R(x,y)=\prod_{k=1}^x\left(1+\frac{2y}{2k-1}\right)
 =\prod_{\substack{0<i<x\\i\ {\rm odd}}}
 \left(1+\frac{4y(x+y)}{i(2x-i)}\right).
\]
Modulo $2^{b+1}$ the reciprocal sum in the last product is
$-\sum_{i<x,\ i\ {\rm odd}}i^{-2}\equiv-x/2$. Indeed the squares
of odd integers depend modulo $2^{b+1}$ only on their classes
modulo $2^b$, inversion permutes the units, and the sum of the
first $x/2$ odd squares is $(x/2)(x^2-1)/3\equiv x/2$ at that
precision. Products of two corrections have valuation at least
$4+2v(y)+2b\ge3+v(xy(x+y))$. This proves the claim.
For odd positive $B,C$ let $h=B+C$. The alternative pair $(B,-h)$
gives
\[
 R(B,C)=\prod_{k=1}^{B}\left(1-\frac{2h}{2k-1}\right)
 \equiv 1-2h\pmod{8h\mathbb Z_2},
\]
because the alternating residues of $(2k-1)^{-1}$ modulo four sum
to one and $4h^2$ is divisible by $8h$.

Take $A$ even and, if any entries are odd, take $B,C$ odd.
Then $1+u=R(A,B+C)R(B,C)$. Both ratios are one modulo four.
Each of $W_n A(B+C)n$ and $W_n BC(B+C)$ is divisible by $n^3$
by expanding $B+C=n-A$ in the second expression and using column
marks. When $B,C$ are odd, $W_n(B+C)$ has the same divisibility
at two. These bounds also discard the product of the two corrections
at precision $3s+3$ after multiplication by $W_n$.
The even-pair formula in both places gives
$-2(A(B+C)n+BC(B+C))=-2n(AB+BC+CA)+2ABC$.
For $B,C$ odd the adjustment is $2(BC-1)(B+C)$.
Modulo four, $BC-1$ is zero for $B\equiv C\bmod4$ and equals
$2BC$ otherwise. This second case is exactly $4\mid A$. The
claimed formula follows.
\end{proof}

\begin{lemma}\label{lem:dyadic-decomp}
For $n$ with $s=v(n)\ge5$ one has
\[
 a_{2n}-a_n\equiv12F(n)-24B(n)-6F(2n)+8n^3L(n)
             \pmod{2^{3s+5}} .
\]
\end{lemma}
\begin{proof}
In the fine array of margin $2n$, terms containing an odd entry
contribute $-6F(2n)$ to this precision. Six-cycles occur in multiples
of four with weights divisible by $2^{3s+3}$, and four active rows
give $2^{4s+4}$. For the all-even arrays $2X$ write $E=\prod_i\epsilon_i$
over the original rows, so their weights are $W_n(X)E\prod_i(1+u_i)$.
Here $E=(-1)^h$ for $h$ active rows. The part
$W_n(X)(E-\sigma(X))$ sums to $12F(n)-24B(n)$ at the required
precision by the support signs and $4s\ge3s+5$.

The four linear sums are equal, by permutations. The factor $E$
can be dropped in their sum, since $E=-1$ forces three active rows,
$2^{3s}\mid W_n$ and $4\mid u_i$. The row lemma then yields
$4\cdot2n^3L(n)$. Terms of degree at least three have valuation at
least $3s+1+4$. The six pair sums are equal, so it suffices to
verify divisibility by $2^{3s+4}$ for a fixed pair $i,j$.
By the row lemma a term could fail only if $v(u_i)=v(u_j)=2$
and $v(W_n)=3s-1$. The even-pair formula shows that an all-even
row cannot give valuation two. Thus just these two rows are active.
In either row the even entry has valuation one, because the odd-pair
formula requires $v(B+C)=1$. Those two even entries lie in the two
columns labelled $i,j$, which therefore require contributions of
valuation one from the inactive rows. At least one inactive row
has such an entry. Its multinomial has valuation at least $s-1$,
and each active row already contributes at least $s$. Consequently
exactly one inactive row contains an entry of valuation one.
Swapping the two inactive labels on both sides pairs these exceptional
terms without fixed points and preserves their values. This supplies
the last factor of two.
\end{proof}

\subsection{Two small polynomial tables}
We show, for $16\mid n$, that
\begin{equation}\label{eq:dyadic-marked}
 L(2n)\equiv L(n),\qquad
 \frac{B(2n)}{(2n)^3}\equiv\frac{B(n)}{n^3}\pmod4 .
\end{equation}
In the polynomial ring over $\mathbb Z/4\mathbb Z$ on $x_1,\ldots,x_4$
write $P_i=\sum_{j\ne i}x_j$, $P=\prod_{i=1}^4P_i$ and
$M_i=P_i-x_1$ for $i=2,3,4$. Write $[n]$ for the coefficient
of $\prod_i x_i^n$. For both quantities at $8\mid n$ we use the form
$[n]P^{n-8}T$ with a fixed polynomial $T$.

First use the four column multinomials, so the variables record row
sums. The term $ABC/n^3$ marks $x_1$ in columns $2,3,4$, and $AB/n^2$
marks it in columns $2,3$. The corresponding formula including the
other terms is
\[
 T_L=P^7P_1x_1^2(x_1-P_2-P_3-P_4)
 +2P^4x_1^2P_1^4\sum_{(i,j,k)} M_i^4 M_j M_k P_j^2P_k^2 ,
\]
where $(i,j,k)$ runs over the cyclic orders of $2,3,4$.
For the second part work modulo two before multiplying by two. Mark
the complement of $x_1$ in column $i$, and $x_1$ in both other
columns $j,k$. The remaining $P_i^{n-1}$ must have $x_1$-degree
divisible by four, and the degrees in $P_j^{n-1},P_k^{n-1}$ must be
even. Splitting off the common power $n-4$, whose degrees are
multiples of four modulo two, turns the three remaining cubes into
$M_i^3,M_jP_j^2,M_kP_k^2$. Including the marks proves the formula.

For $B$ use the rows, with omitted labels $(1,2)$. Mark one
alternating matching of odd entries. The triples (row, marked column,
other odd column) are
\[
 \mathcal I=\{(2,3,4),(3,4,1),(4,1,3)\}.
\]
In the row $i$ of a triple $(i,j,k)$ let $T_{ijk}$ be obtained from
$P_i^7$ by retaining exactly the monomials with even exponent $u$
of $x_j$ and odd exponent of $x_k$, and multiplying their
coefficients by $(-1)^{u/2}$. Then
\[
 T_B=P_1^8\prod_{(i,j,k)\in\mathcal I}x_j T_{ijk}.
\]
Indeed the valuation-normalized weight $W_n/n^3$ removes one
factor $n$ per marked row, leaving the inverse of each original odd
entry. The inverse of $u+1$ modulo four is $(-1)^{u/2}$.
All exponents in $P_i^{n-8}$ are multiples of four modulo four
in the sense that coefficients at other exponents vanish. This follows
from $P_i^8\equiv P_i(x_1^4,\ldots,x_4^4)^2\bmod4$ by two
successive squarings. By the same argument, every first-row term with
an odd entry has coefficient zero modulo four.

Let $\mathcal C$ delete terms with an odd exponent and halve all
remaining exponents. If $4\mid u$ then
$P^u\equiv P(x_1^2,\ldots,x_4^2)^{u/2}\bmod4$ by squaring the
modulo-two identity. Starting from $[n]P^{n-8}T$, two such extractions
at $8\mid n$ therefore give $[n/4]P^{n/4-2}\mathcal C^2T$.
At $16\mid n$ a third gives
$[n/8]P^{n/8-2}\mathcal C(P^2\mathcal C^2T)$. For each of these
two starting polynomials the following table records the numbers
of coefficients $1,2,3$ modulo four. The last column is the number
of nonzero coefficients in the difference of the last two polynomials.
\[
\begin{array}{c|c|c|c|c}
 &\mathcal CT&\mathcal C^2T&\mathcal C(P^2\mathcal C^2T)&
 \text{difference}\\\hline
 T_L&(0,282,0)&(0,48,0)&(0,48,0)&0\\
 T_B&(133,115,98)&(4,11,23)&(4,11,23)&0
\end{array}
\]
These are finite polynomial identities. To reproduce them keep the
four exponents as a key, add keys and multiply coefficients in every
product, and collect equal keys modulo four. Apply the stated filter
and compare all keys, including those appearing in only one polynomial.
The file \texttt{mark.py} performs these operations. Applying the third
extraction at $2n$ and the second at $n$ proves \eqref{eq:dyadic-marked}.

\subsection{The square mass as a finite sum with periodic coefficients}
We next prove
\begin{equation}\label{eq:dyadic-face-stable}
 \frac{2F(2n)}{(2n)^3}\equiv\frac{2F(n)}{n^3}\pmod {16}
 \qquad(128\mid n).
\end{equation}
Use rows 1 and 2 and columns 3 and 4 for the odd square.
Write $2a,2b$ for its row margins and $2c,2d$ for its column margins,
ordering the other two rows and columns so the opposite block has
row margins $2c,2d$ and column margins $2a,2b$. Each remaining
connector has size $n$ minus the corresponding margin.
Here $l=a+b=c+d$ and all four numbers $a,b,c,d$ are positive
and at most $n/2$. Put
\[
 O(a,b,c)=\sum_{j\ {\rm odd}}\binom{2a}j\binom{2b}{2c-j}.
\]
The summand for the four margins in $F(n)$ is
\[
 \prod_{u\in(a,b,c,d)}\binom n{2u}\ \cdot
 O(a,b,c)\left(\binom{2l}{2a}-O(c,d,a)\right),
\]
with multiplicities in the product. This follows by first choosing
the connectors, and then the entries of each $2$ by $2$ block.
The term involving the product of the two odd sums has four active
rows. Its weight is divisible by $2^{4v(n)}$, hence after multiplication
by $2/n^3$ it vanishes modulo sixteen for $v(n)\ge3$.

Extract $x^{2c}$ after expanding each $(1+x)^{2a}$ as
$(1+x^2+2x)^a$ and likewise for $b$. In each factor the number
of chosen terms $2x$ must be odd, and their total is $2j$. We obtain
\[
 O(a,b,c)=4ab\sum_{1\le j\le l/2}4^{j-1}B_j(c,d)t_j(a,b),
 \qquad B_j(c,d)=\binom{l-2j}{c-j},
\]
\[
 t_j(a,b)=\sum_{\substack{1\le u<2j\\u\ {\rm odd}}}
 \frac{\binom{a-1}{u-1}\binom{b-1}{2j-u-1}}{u(2j-u)}
 \in\mathbb Z_2 .
\]
Take any binomial with negative upper or lower entry to be zero.
Marking $2a,2b,2c$ now turns the contribution to $2F(n)/n^3$ into
\begin{equation}\label{eq:dyadic-face-six}
 \binom{n-1}{2a-1}\binom{n-1}{2b-1}
 \binom{n-1}{2c-1}\binom n{2d}\binom{2l}{2a}\,
 4^{j-1}t_j(a,b)\frac{B_j(c,d)}{c}.
\end{equation}

For $j\ge4$, interchange $c,d$ before marking if necessary to take
$h=v(c)\le v(d)$. Let $b_j=\lceil\log_2 j\rceil$. If $h>b_j$,
adding $c-j$ to $d-j$ has at least $h-b_j$ binary carries,
since in both numbers the digits from $b_j$ through $h-1$ are one.
The digit-sum formula for factorials therefore gives
$v(B_j)\ge\max(0,h-b_j)$ whenever the term is nonzero. Thus the
valuation from $4^{j-1}B_j/c$ is at least $2j-2-b_j\ge4$.
This deletes all $j\ge4$ at the required precision.

For $1\le j\le3$ the following two cases remove any unbounded
division. Apply them separately for each $j$.
\begin{enumerate}
\item If $2^j\nmid c$, use \eqref{eq:dyadic-face-six}. Give it
multiplicity two when $2^j\mid d$ and one otherwise. This accounts
for the omitted case $2^j\mid c$, $2^j\nmid d$ by symmetry before
marking. Since $v(c)\le j-1$, first cancel the necessary power
of two from $4^{j-1}$, then invert the odd part of $c$.
\item If $2^j$ divides both, replace $B_j/c$ by
\[
 \binom{l-j}c\,
 \frac{\prod_{i=1}^{j-1}(c-i)}{\prod_{i=j}^{2j-1}(l-i)} .
\]
This follows by factorial cancellation. The denominator has
valuation $0,1,2$ for $j=1,2,3$, respectively, and the factor
$4^{j-1}$ again cancels all powers of two.
\end{enumerate}
The computed weights, excluding the six binomial factors, depend
modulo sixteen only on $a,b,c,d$ modulo sixteen. Indeed the loss
to division is at most $j-1$, so the residual power of two is at
least $j-1$. Dividing a known residue by $2^{j-1}$ retains
$4-(j-1)$ bits. The required binomials in $t_j$ have lower index
at most $2j-2$. By Vandermonde's convolution, changing the upper
index by sixteen changes such a binomial by a multiple of
$2^{4-(j-1)}$, since $v\binom{16}u=4-v(u)$ for $1\le u\le4$
and $v(u)\le j-1$ for $u\le2j-2$.
Consequently all removable quotients can be computed from least
nonnegative representatives, interpreting $\binom{-1}u=(-1)^u$
only in the polynomial defining $t_j$ when a representative is zero.
The ranges can be extended to $a,b,c\ge0$, with $d=a+b-c$.
Zero $a,b,c$ are killed by the first three binomials and negative
$d$ by the fourth. At $d=0$ the sixth binomial vanishes in both cases.

\subsection{A fixed table for the square}
For an integer $t$ put $f(t)=\prod_{1\le i\le t\bmod16,\ i\ {\rm odd}}i$
in $\mathbb Z/16\mathbb Z$, using least nonnegative residues. A complete
block of eight odd factors has product one modulo sixteen. Define
\[
 \phi(U,V)=\frac{f(U)}{f(V)f(U-V)}
 \begin{cases}
 U-V+1&U\ {\rm even},\ V\ {\rm odd},\\
 1&\text{otherwise}.
 \end{cases}
\]
Separating even and odd factorial factors gives
\[
 \binom UV\equiv\phi(U,V)
 \binom{\lfloor U/2\rfloor}{\lfloor V/2\rfloor}\pmod{16}.
\]
In the exceptional parity case there is one fewer even factor in
the two denominator factorials, producing $U-V+1$. The identity
also holds under our zero convention. If $V>U\ge0$ and the reduced
binomial is nonzero, then $U$ is even and $V=U+1$, and the multiplier
is zero.

We describe the entire table calculation so that it can be checked
with modular integer arithmetic. Write
\[
 \mathcal V(t,a,b,c)=(t,a,t,b,t,c,t,a+b-c,a+b,a,a+b,c).
\]
A state is a vector $w$ of twelve integer shifts with a coefficient
table $q_w(a,b,c)$ indexed by three residues modulo sixteen. It represents
the sum over nonnegative $a,b,c$ of this coefficient times the product
of the six binomials whose successive upper and lower entries are
$\mathcal V(t,a,b,c)+w$. The orders are always finite by the first
three binomials. To initialize at $t=n/2$, assume $16\mid n$ and
halve the first five binomials of \eqref{eq:dyadic-face-six} once.
Each shift vector is
\[
 (-1,-1,-1,-1,-1,-1,0,0,0,0,\alpha,\beta),
 \qquad
 (\alpha,\beta)=(-2j,-j)\ \text{or}\ (-j,0),
\]
according to the two cases just described. Multiply the corresponding
weights, set to zero off their prescribed residue classes, by
\[
 \phi(-1,2a-1)\phi(-1,2b-1)\phi(-1,2c-1)
 \phi(0,2d)\phi(2l,2a).
\]
Denote this list of tables by $Z_0$.

For $16\mid t$ a single transition replaces $t$ by $t/2$.
Start empty output tables. For each input state $w$ and each
$\eta\in\{0,1\}^3$ use the output shift
$w'=\lfloor(\mathcal V(0,\eta)+w)/2\rfloor$ componentwise.
For each $x\in\{0,\ldots,7\}^3$ put $y=2x+\eta$ and
$z=\mathcal V(0,y)+w$, and add
\[
         q_w(y)\prod_{i=1}^6\phi(z_{2i-1},z_{2i})
\]
to the entry $x$ at $w'$ modulo sixteen. Here the three-vector
argument abbreviates the last three scalar arguments of $\mathcal V$.
Repeat the resulting data periodically with period eight in each
coordinate to fill all sixteen residues, and drop zero tables.
This rule is exactly the partition of the three summation indices by
parity, followed by the displayed binomial identity. In particular
it holds for all higher digits of $t$.

Writing $Z_i$ for the list after $i$ transitions, the finite
calculation in \texttt{face.cpp} gives
\[
\begin{array}{c|rrrr}
 i&1&2&3&4\\\hline
 \text{nonzero shift tables}&16&18&17&17\\
 \text{nonzero entries}&32256&53248&52224&52224
\end{array}
\qquad Z_4=Z_3 .
\]
The equality compares every key and every coefficient modulo sixteen.
At $128\mid n$, three transitions starting with $n/2$ and four starting
with $n$ are legitimate. Both terminate at $n/16$ with identical tables.
This proves \eqref{eq:dyadic-face-stable} for every such $n$.

\subsection{Starting heights and conclusion}
Write $E(n)=(a_{2n}-a_n)/(4n^3)$. For $128\mid n$ put
$f_n=2F(n)/n^3$ and $b_n=B(n)/n^3$. The face computation gives
$f_n\in\mathbb Z_2$ and $f_{2n}\equiv f_n\bmod16$.
The decomposition lemma yields
\[
 E(n)\equiv \tfrac32 f_n-6b_n-6 f_{2n}+2L(n)
       \pmod{8\mathbb Z_2}.
\]
In particular $E(2n)-E(n)\in8\mathbb Z_2$ by
\eqref{eq:dyadic-marked} and \eqref{eq:dyadic-face-stable}.
It remains to check the starting heights, including $j=8$.

For every $n$ one has $a_n\equiv3^n\bmod 8$. Indeed the summand of index $i>0$ in
\eqref{d:eq:Adelta-sum} has valuation $4s_2(i)+s_2(n-3i)-s_2(n+i)$
by the factorial digit formula, where $s_2$ is the binary digit sum.
The equality $n+i=n-3i+4i$ bounds this below by $3s_2(i)$.
We use the constant-term form of Dwork's congruence
\cite[Eq.~(3)]{MVdyadic}:
\begin{equation}\label{eq:dyadic-dwork}
 a_{t+b2^k}a_{\lfloor t/2\rfloor}\equiv
 a_t a_{\lfloor t/2\rfloor+b2^{k-1}}\pmod{2^k}
 \quad (t,b\ge0,\ k\ge1).
\end{equation}
To check its hypothesis, the exponent vectors of our Laurent
polynomial have coordinates at least $-1$ and sum at most one.
The only possible interior lattice point is the origin.
For every nonzero real linear functional on the three coordinates,
adjoin a fourth weight zero. On each row the maximal weight is at
least the average of the three allowed entries, strictly so on at
least one row since the four weights are not all equal. The highest
weight parts have nonzero product. Their total maximal weight exceeds
the sum of the four weights, which is removed by the denominator.
Thus the origin is interior by separation.

For $2\le j\le8$ take $k=3j+2$. By \eqref{eq:dyadic-dwork} and
oddness, $a_{2^jm}/a_{2^{j-1}m}$ modulo $2^k$ is determined by
$m\bmod 2^{2j+2}$. Since $a_{2^{j-1}m}\equiv1\bmod8$, it is enough
to check the additive congruence at every odd positive representative
below this modulus. The program \texttt{base.cpp} gives
\[
\begin{array}{c|rrrrrrr}
 j&2&3&4&5&6&7&8\\\hline
 \text{representatives}&32&128&512&2048&8192&32768&131072\\
 \text{failures}&0&0&0&0&0&0&0
\end{array}
\]
For the verification put $r_k=a_k/a_{k-1}$ for $k\ge1$. The
recurrence \eqref{d:eq:Adelta-rec} gives $r_1=3$ and
\[
 r_{k+1}=\frac{(2k+1)(7k(k+1)+3)-81k^3/r_k}{(k+1)^3}.
\]
The numerator is computed modulo $2^{128}$. An odd representative
of $r_k$ correct modulo $2^{128-3v(k)}$ suffices since inversion
preserves precision and multiplication by $k^3$ restores the lost
bits. Stripping the power of two in the new denominator and multiplying
by the inverse odd cube preserves the invariant. Iterating
$x\mapsto x(2-ux)$ six times from $x=u$ for odd $u$ gives its inverse
modulo $2^{128}$ since $1-u^2$ is divisible by eight and the error
is squared at each iteration. The products of the ratios through any
index below $2^{26}$ are correct to at least $128-3\cdot25=53$ bits.
The 32 bits retained for the half indices therefore suffice for every
test, whose largest $k$-precision is $26$.

\begin{proof}[Proof of Theorem~\ref{thm:dyadic-all}]
Putting $n=2^{j-1}m$, the normalized left side of
\eqref{eq:dyadic-extra} is $m^3 E(n)$. Stability starting at $j=8$
and the finite initial tables prove \eqref{eq:dyadic-extra}.
At $3m$ and $m$ the two right sides differ by $4m$, of valuation
two. Hence $v(D(2^jm)-D(2^{j-1}m))=3j+1$ for every $j\ge2$.
Summing consecutive differences proves \eqref{eq:dyadic-all} because
the first summand has strictly smallest valuation. The sequence
$D(2^im)$ therefore has a limit in $\mathbb Z_2$ differing from
its $i$th value by an element of valuation $3i+4$ for $i\ge1$.
A nonzero limit gives its own finite valuation eventually. A zero
limit gives exactly $3i+4$ at every positive height. In either case
\eqref{eq:dyadic-all} excludes two distinct positive zero heights.
\end{proof}

\subsection{The odd level and two arbitrary dilation factors}
\label{sec:dyadic-ratios}
The additive separation in \eqref{eq:dyadic-all} concerns positive
heights. Passing to ratios also separates height zero, where the
additive differences need not have a fixed valuation.

\begin{theorem}\label{thm:dyadic-ratios}
Let $b,d,m$ be positive integers with $m$ odd. Write
$e=\min(v(b),v(d))$, $b'=2^{-e}b$, $d'=2^{-e}d$, and set
\[
 U_i=\frac{a_{2^i b m}}{a_{2^i d m}}\quad(i\ge0).
\]
Suppose that $b'\not\equiv d'\pmod4$. Then for $0\le i<j$, with
$h=i+e$, one has
\begin{equation}\label{eq:dyadic-general-ratio}
 v(U_j-U_i)=
 \begin{cases}
 3h+4,& b',d'\text{ both odd},\\
 1,& b'd'\text{ even and }h=0,\\
 3h+2,& b'd'\text{ even and }h\ge1.
 \end{cases}
\end{equation}
In particular, for any fixed rational $c$, the equation
$a_{bn}=c\,a_{dn}$ has at most one positive solution with any prescribed
odd part. For $b=3$, $d=c=1$, this includes the odd candidate itself.
\end{theorem}
\begin{proof}
For odd $u\ge1$ write
\[
 f_h(u)=a_{2^{h+1}u}/a_{2^hu}\qquad(h\ge0).
\]
All terms are units. For $h\ge1$, \eqref{eq:dyadic-extra} with
$j=h+1$ and $a_{2^hu}\equiv1\pmod8$ give
\begin{equation}\label{eq:dyadic-ratio-inc}
 f_h(u)\equiv 1+2^{3h+2}(5+2u)\pmod {2^{3h+5}} .
\end{equation}
For $h=0$ apply \eqref{eq:dyadic-dwork} at precision $k=5$
to $2u=2r+32q$, where $1\le r<16$ is odd. Dividing by the two
odd denominators gives $f_0(u)\equiv a_{2r}/a_r\pmod {32}$.
Here are all the residues, obtained from \eqref{d:eq:Adelta-rec}
by exact division in the integers before reduction.
\[
\begin{array}{c|rrrrrrrr}
 r&1&3&5&7&9&11&13&15\\ \hline
 a_r&3&3&11&3&27&11&27&3\\
 a_{2r}&9&25&1&25&17&17&17&25\\
 a_{2r}/a_r&3&19&3&19&3&19&3&19
\end{array}
\]
Thus $f_0(u)\equiv3+8(u-1)\pmod {32}$.

When $b',d'$ are odd, $U_{i+1}/U_i=f_h(b'm)/f_h(d'm)$.
At $h=0$ the difference of the two $f_0$ values is
$8(b'-d')m$ modulo $32$, of valuation four. At $h\ge1$ their
difference is $2^{3h+3}(b'-d')m$ modulo $2^{3h+5}$ by
\eqref{eq:dyadic-ratio-inc}. Its valuation is $3h+4$, since
$v(b'-d')=1$. Division by a unit and multiplication by $U_i$
preserve these valuations.

Otherwise, after interchanging the two factors if necessary, write
$b'=2^t w$ with $t\ge1$ and $w,d'$ odd. Interchanging replaces each
$U_i$ by its inverse and preserves the valuation of a difference.
Now $U_{i+1}/U_i=f_{h+t}(wm)/f_h(d'm)$. The valuations of
$f_s(u)-1$ are $1$ for $s=0$ and $3s+2$ for $s\ge1$, independently
of odd $u$. The two valuations are distinct, so that the valuation
of the difference is the one at $s=h$.

In each case the successive valuations increase strictly with $i$.
In the sum $U_j-U_i=\sum_{r=i}^{j-1}(U_{r+1}-U_r)$ only the first
summand has minimal valuation. This proves
\eqref{eq:dyadic-general-ratio}, and in particular the $U_i$ are
pairwise distinct.
\end{proof}

\begin{corollary}\label{cor:dyadic-unique-height}
For each odd $m\ge1$, the limit
$U_\infty(m)=\lim_{i\to\infty}a_{3\cdot 2^i m}/a_{2^i m}$
exists in $\mathbb Z_2^\times$. Put $H=v(U_\infty(m)-1)$. Then
\[
 v(D(2^i m))=
   \min\{H,3i+4\}\quad\text{if }H\ne3i+4,
 \qquad
 v(D(2^i m))\ge3i+5\quad\text{if }H=3i+4.
\]
A zero is possible only at $i=(H-4)/3$ with $H$ finite and
$H\in\{4,7,10,\ldots\}$. In particular an even solution with odd
part $m$ requires $v(D(m))=4$.
\end{corollary}
\begin{proof}
For $b=3$ and $d=1$, \eqref{eq:dyadic-general-ratio} shows that
$(U_i)$ is Cauchy and that $v(U_\infty(m)-U_i)=3i+4$: all terms
after the first in the telescoping tail vanish modulo $2^{3i+5}$.
Now $v(D(2^im))=v(U_i-1)$ because $a_{2^i m}$ is odd.
Subtracting $U_\infty(m)-U_i$ from $U_\infty(m)-1$ gives the
smaller valuation when these differ. When they agree, their odd
parts cancel modulo two. Finally, if $U_i=1$ with $i\ge1$, then
$v(U_0-1)=v(U_0-U_i)=4$.
\end{proof}

\subsection{A uniform exclusion for small odd parts}
\begin{corollary}\label{cor:oddparts}
If $n=2^i m$ with $m$ positive and odd, $m<2^{20}$ and $i\ge0$,
then $D(n)=0$ if and only if $n=1$.
\end{corollary}
\begin{proof}
Let $d_i(m)=D(2^i m)$. By \eqref{eq:dyadic-all},
if $i\ge1$ and $d_i(m)\not\equiv0\bmod 2^{3i+4}$, then
$d_j(m)\ne0$ for every $j>i$. This permits a finite calculation
independent of the upper height. Here are the counts of odd parts
$m<2^{20}$ by the valuation of $d_7(m)$, with the last class
truncated at precision $25$.
\[
\begin{array}{c|rrrrrrrr}
v&3&4&5&6&7&8&9&10\\ \hline
\#&262706&130128&66111&32286&16271&8368&4137&2120\\[2pt]
v&11&12&13&14&15&16&17&18\\ \hline
\#&1062&571&255&140&67&28&12&13\\[2pt]
v&19&20&21&22&23&24&\ge25&\\ \hline
\#&8&3&0&1&0&0&1&
\end{array}
\]
The sole residue zero modulo $2^{25}$ occurs at $m=221921$.
For that odd part the refinement is
\[
 d_9(221921)\equiv402653184=3\cdot2^{27}\pmod{2^{31}},
\]
so no height above nine can be a solution there either.
All indices through height nine in the stated range are below
$2^{29}$ and are already covered by
Theorem~\ref{thm:uniform-cubic-certificate}.

For the exact calculation in \texttt{odd\_parts.cpp}, iterate the
ratios from the starting-height calculation through
$3\cdot2^7(2^{20}-1)=402652800$. Keep the low $32$ bits of
$a_{2^7u}$ for every odd $u<3\cdot2^{20}$ in range, and the entries
at $2^9\cdot221921$ and $3\cdot2^9\cdot221921=340870656$.
All indices are below $2^{29}$, so at least $128-3\cdot28=44$
bits are correct. Subtract the entries at $3m$ and $m$ in the
height-seven array, mask to $25$ bits, and count trailing zero bits
for each nonzero result. For the unique remaining class subtract
the two height-nine entries and mask to $31$ bits. This computation
proves the table using only the integer recurrence.
\end{proof}

\subsection{Exclusions with arbitrarily many nonzero binary digits}
\label{sec:dyadic-families}
Write $h_2(n)$ for the number of maximal runs of ones in the binary
expansion of $n$, and $e_j(n)$ for its digit in position $j$, starting
at position zero and extending by zeros on the left. The first test
requires no separation of the digits.
\begin{proposition}\label{prop:dyadic-runs}
For every $n\ge1$,
\[
 D(n)\equiv8\big(h_2(3n)-h_2(n)\big)\pmod{16}.
\]
If the two run counts have opposite parity, then $v(D(2^i n))=3$
for all $i\ge0$.
\end{proposition}
\begin{proof}
In \eqref{d:eq:Adelta-sum}, the digit-sum bound used above shows that
only positive summation indices $2^t$ can contribute modulo sixteen
besides the initial term. Such an index contributes eight precisely
when adding $4\cdot2^t$ to $n-3\cdot2^t$ has no carry.
Indeed the valuation is three plus the number of carries and every
odd multiple of eight is eight modulo sixteen. In terms of
$\lfloor n/2^t\rfloor\bmod8$ the allowed residues are $3,4,5,6$.
These already imply $n\ge3\cdot2^t$ and their indicator modulo two is
$e_{t+2}(n)+e_{t+1}(n)e_t(n)$. The sum of the first digits is
$s_2(n)-e_0(n)-e_1(n)$ and the adjacent pairs number
$s_2(n)-h_2(n)$, since a run of length $u$ contains $u-1$ pairs.
Consequently
\[
 a_n\equiv3^n+8\big(h_2(n)+e_0(n)+e_1(n)\big)\pmod{16}.
\]
The digit $e_0$ is unchanged under tripling and
$e_1(3n)-e_1(n)\equiv e_0(n)\pmod2$, by $3n=n+2n$.
Also $3^{3n}-3^n=3^n((1+8)^n-1)\equiv8e_0(n)\pmod{16}$.
The two digit corrections thus cancel. Multiplication by $2^i$
preserves run counts, proving the last assertion.
\end{proof}

The following test works at unrestricted precision. For odd $w\ge1$
write $U_i(w)=a_{3\cdot2^i w}/a_{2^i w}$ and use the limit
$U_\infty(w)$ of Corollary~\ref{cor:dyadic-unique-height}.
\begin{theorem}\label{thm:dyadic-repeat}
Fix a positive odd integer $w$ with its usual binary expansion, and let $L$ be the number of binary
digits of $3w$. Take integers $r\ge2$, $i\ge0$ and
$0=g_1<\cdots<g_r$. Set
\[
 n=2^i w\sum_{s=1}^r2^{g_s},\qquad
 H_w=v(U_\infty(w)-1),\qquad T=\min\{H_w+v(r),3i+4\}.
\]
If $H_w+v(r)\ne3i+4$ and $g_{s+1}-g_s\ge L+T$ for all $s<r$,
then $v(D(n))=T$. In particular, when $w=1$ the conclusion is
\[
 v(D(n))=4+\min\{v(r),3i\}
 \quad\text{if }v(r)\ne3i,\qquad
 g_{s+1}-g_s\ge6+\min\{v(r),3i\}.
\]
For $w=1$ and $i=0$ the next formula also covers odd $r$.
\[
 v(D(n))=4+v(r-1)
 \qquad\text{if }g_{s+1}-g_s\ge6+v(r-1)\quad(s<r).
\]
\end{theorem}
\begin{proof}
At any precision $k\ge1$ define
$C_k(x)=a_x/a_{\lfloor x/2\rfloor}\bmod2^k$ for $0\le x<2^k$.
By \eqref{eq:dyadic-dwork} and repeated division by the odd terms,
\[
 a_N\equiv\prod_{j\ge0}
 C_k\big(\lfloor N/2^j\rfloor\bmod2^k\big)\pmod {2^k}.
\]
The product terminates since $C_k(0)=1$. The argument of each factor
consists of the $k$ binary digits starting in position $j$.
Suppose $g_{s+1}-g_s\ge L+k-1$. For $N=n$ or $3n$, the digit
blocks of length at most $L$ do not overlap, so adding them causes
no carries. The distance from the last possible nonzero position
of a block to the first position of the next is at least $k$.
Thus no factor in the product can see nonzero digits of two blocks.
Each factor that is not one therefore agrees with the factor of the
isolated block in the same position. Taking the quotient gives
\[
 \frac{a_{3n}}{a_n}\equiv\prod_{s=1}^r U_{i+g_s}(w)
 \equiv U_i(w)U_\infty(w)^{r-1}\pmod{2^k}.
\]
In the second step, $i+g_s\ge k$ for $s\ge2$ and
$v(U_{i+g_s}(w)-U_\infty(w))=3(i+g_s)+4$.

For any $z\in1+8\mathbb Z_2$ and positive integer $q$,
$v(z^q-1)=v(z-1)+v(q)$, with the convention $+\infty+t=+\infty$.
Indeed for odd $q$ the geometric sum is odd, and each doubling
introduces a factor $z^q+1$ of valuation one.
Apply this to $z=U_\infty(w)$, a unit congruent to one modulo eight.
In the decomposition
\[
 U_i(w)z^{r-1}-1=(z^r-1)+(U_i(w)-z)z^{r-1}
\]
the two terms have valuations $H_w+v(r)$ and $3i+4$.
When these differ, precision $k=T+1$ determines the smaller valuation
exactly. Multiplying by the unit $a_n$ does not change it.

Finally $U_0(1)=1$, so $H_1=4$ by
Corollary~\ref{cor:dyadic-unique-height} and its proof. Here $L=2$.
At height zero the product reduces to $U_\infty(1)^{r-1}$ and
$k=5+v(r-1)$ suffices, giving the last formula.
\end{proof}

\begin{corollary}\label{cor:repeated-resonance}
Keep the notation of Theorem~\ref{thm:dyadic-repeat} and suppose
$H_w\le3i+4$. There is a unique $\rho_i(w)\in\mathbb Z_2$ satisfying
\[
 U_i(w)U_\infty(w)^{\rho_i(w)-1}=1,\qquad
 v(\rho_i(w))=3i+4-H_w .
\]
If $r\ne\rho_i(w)$, put $T'=H_w+v(r-\rho_i(w))$.
Then $v(D(n))=T'$ whenever $g_{s+1}-g_s\ge L+T'$ for all $s<r$.
This includes the case of equal valuations in the two terms of
the preceding proof. For each integer $b\ge1$ the exceptional
condition $v(r-\rho_i(w))\ge b$ picks out just one class modulo $2^b$.
\end{corollary}
\begin{proof}
Write $z=U_\infty(w)$ and $h=H_w<\infty$. The power formula above
gives $v(z^a-z^b)=h+v(a-b)$ for distinct nonnegative integers
$a,b$. Thus $x\mapsto z^x$ extends continuously to $\mathbb Z_2$
and satisfies the same distance formula there. At each precision
$k\ge1$ it maps the $2^k$ exponent classes modulo $2^k$ injectively
onto the $2^k$ classes congruent to one modulo $2^h$ in
$\mathbb Z/2^{h+k}\mathbb Z$. These bijections are compatible.
Since $v(z/U_i(w)-1)=3i+4\ge h$, there is exactly one exponent
$\rho_i(w)$ with $z^{\rho_i(w)}=z/U_i(w)$. Comparing with $z^0$
gives its valuation. In particular its first $b$ bits can be
found by lifting one bit at a time using $z$ modulo $2^{h+b}$.
The limit $z$ at this precision may be replaced by $U_j(w)$ as
soon as $3j+4\ge h+b$.

At precision $T'+1$ the block separation used in the theorem gives
$a_{3n}/a_n\equiv U_i(w)z^{r-1}$. The right side differs from
one by a unit times $z^r-z^{\rho_i(w)}$, of valuation $T'$.
Since $a_n$ is odd this proves the result. When the exponent is
exactly the exceptional one this argument gives no finite value
of $T'$ and makes no claim of an integer zero.
\end{proof}

\begin{corollary}\label{cor:dyadic-weight-sieve}
Let $k\ge5$ and take $w=1$ in Theorem~\ref{thm:dyadic-repeat},
with all gaps at least $k+1$. As the initial height $i$ varies,
the congruence $D(n)\equiv0\pmod{2^k}$ is possible in exactly
\[
 1+\left\lceil\frac{k-4}{3}\right\rceil
 \quad\text{residue classes of the weight }r\pmod{2^{k-4}}.
\]
At $k=12$, if all gaps are at least thirteen, an exact zero requires
$r\bmod256\in\{0,1,120,192\}$. In particular every number
whose binary expansion has eight ones with
gaps of at least thirteen is excluded at every height.
\end{corollary}
\begin{proof}
Set $z=U_\infty(1)$ and $s=\lceil(k-4)/3\rceil$.
We have $v(z-1)=4$, and the formula for $v(z^q-1)$ shows that
$z$ has order $2^{k-4}$ modulo $2^k$. It therefore generates all
residues congruent to one modulo sixteen. Every $U_i(1)$ is in
this group by \eqref{eq:dyadic-general-ratio} and $U_0(1)=1$.
The product formula in the proof of Theorem~\ref{thm:dyadic-repeat} gives the equivalence
\[
 D(n)\equiv0\pmod {2^k}
 \quad\Longleftrightarrow\quad
 z^r\equiv z/U_i(1)\pmod{2^k}.
\]
For each $i$ there is exactly one class of $r$. For $i\ge s$ the
class is zero because $U_i(1)\equiv z\pmod{2^k}$. The earlier
classes are pairwise distinct and nonzero by
\eqref{eq:dyadic-general-ratio}, since $3i+4<k$ for $i<s$.

At $k=12$ one has $s=3$. The recurrence through $a_{24}$ and
division by odd units give the following complete table modulo $4096$:
\[
\begin{array}{c|rrrr}
 i&0&1&2&\ge3\\\hline
 U_i(1)&1&1937&1809&785\\
 r\bmod256&1&120&192&0
\end{array}
\]
For a direct check use $785^{119}\cdot1937\equiv
785^{191}\cdot1809\equiv1\pmod{4096}$ and $785^{256}\equiv1$.
These conditions concern congruences only. The surviving classes
do not assert equality of the integers.
\end{proof}

For small examples, $3$ and $9$ have respectively one and two runs,
so that $v(D(3\cdot2^i))=3$ at every height. For $n=65=1+2^6$
the height-zero formula gives $v(D(65))=4$. For
$n=2(1+2^7)=258$ the two weights in the minimum are $1$ and $3$,
so $v(D(258))=5$. At $n=9=1+2^3$ the height-zero gap condition
fails, and direct substitution gives $v(D(9))=11$ instead of four.
This illustrates why the spacing hypothesis matters.

\subsection{Varying an internal binary gap}
\label{sec:dyadic-shift}
For an integer $h\ge1$ put $\ell(h)=\lfloor\log_2 h\rfloor$ and
$R(h)=a_{3h}/a_h$. We now vary the position of the upper block while
keeping both blocks fixed. The only restriction on their separation
for the ratio is that the lower block still fits after tripling.

\begin{theorem}\label{thm:dyadic-shift}
Let $m$ be a positive odd integer, $r\ge1$ and $x=2^r m$.
For every $1\le h<2^r$ one has
\begin{equation}\label{eq:dyadic-shift-single}
 v(a_{x+h}-a_xa_h)=r+2-\ell(h).
\end{equation}
If $3h<2^r$, then
\begin{equation}\label{eq:dyadic-shift-ratio}
 v\big(R(2^r m+h)-U_\infty(m)R(h)\big)=r+2-\ell(3h).
\end{equation}
In particular, for fixed $m,h\ge1$ with $m$ odd there is at most
one $r$ with $3h<2^r$ and $D(2^r m+h)=0$.
\end{theorem}
\begin{proof}
\emph{Factorization of the recurrence.}
Use the formal series $A(z)=\sum_{j\ge0}a_jz^j$,
the operator $\theta=z\,d/dz$ and the polynomial $P=1-14z+81z^2$.
The recurrence says $\mathcal L A=0$, where
\[
 \mathcal L=\theta^3-z(2\theta+1)(7\theta(\theta+1)+3)
              +81z^2(\theta+1)^3 .
\]
Take the square root of $P$ with constant term one and set
$S=A\sqrt P$. We claim that for any formal series $f$,
\begin{equation}\label{eq:dyadic-shift-factor}
 \mathcal L(Af)=PA S^{-3}(S\theta)^3f .
\end{equation}
To verify this put $u=(\theta P)/(2P)$ and
$q=3z(27z-2)/(4P)$. Differentiation gives
\[
 3u=\frac{-21z+243z^2}{P},\quad
 \theta u+2u^2+4q=\frac{-13z+243z^2}{P},\quad
 2\theta q+4uq=\frac{-3z+81z^2}{P}.
\]
These are the coefficients of $\theta^2,\theta,1$ in $P^{-1}\mathcal L$.
Let $Y(0)=1$ solve $\theta^2Y+u\theta Y+qY=0$. The series exists
uniquely over $\mathbb Q$ by division by $j^2$ at degree $j\ge1$,
since $u(0)=q(0)=0$. For $W=Y^2$,
\[
 \theta W=2Y\theta Y,\qquad
 \theta^2W=2(\theta Y)^2-u\theta W-2qW .
\]
Differentiating once more and substituting
$\theta^2Y=-u\theta Y-qY$ gives
$\theta^3 W=-3u\theta^2 W-(\theta u+2u^2+4q)\theta W
 -(2\theta q+4uq)W$. Thus $W=A$ by uniqueness in the recurrence.
Writing $w=\theta A/A=2\theta Y/Y$ gives
$2\theta w+w^2+2uw+4q=0$. Set $\lambda=\theta S/S=w+u$.
In $(PA)^{-1}\mathcal L(Af)$ the constant coefficient acting on $f$
vanishes. The coefficients of $\theta^2f$ and $\theta f$ are
$3\lambda$ and
\[
 3(\theta w+w^2)+6uw+\theta u+2u^2+4q
     =\theta\lambda+2\lambda^2,
\]
respectively. Expanding $S^{-3}(S\theta)^3$ gives these same
coefficients and leading coefficient one, proving
\eqref{eq:dyadic-shift-factor}.

\emph{A shifted solution and an integral error estimate.}
Put
\[
 A_x=\sum_{j\ge0}\frac{a_{x+j}}{a_x}z^j,\quad
 F_x=A_x/A,\quad \mathcal D_x=S(\theta+x),\quad
 G_x=A^2\sqrt P\left(1-81z\frac{a_{x-1}}{a_x}\right).
\]
The coefficients of $z^{-x}\mathcal L(z^x A_x)$ vanish in degrees
$j\ge2$ by the recurrence. At degrees zero and one they are $x^3$
and $-81x^3a_{x-1}/a_x$, respectively. Applying
\eqref{eq:dyadic-shift-factor} to $z^xF_x$ therefore yields
$\mathcal D_x^3 F_x=x^3G_x$, since $S^3/(PA)=A^2\sqrt P$.

Let $B(0)=0$ and $\theta B=S^{-1}-1$. Then
$\mathcal D_x\exp(xB)=x\exp(xB)$, whence
\begin{equation}\label{eq:dyadic-shift-err}
 \mathcal D_x^3(F_x-\exp(xB))=x^3(G_x-\exp(xB)).
\end{equation}
We have $A\equiv(1-3z)^{-1}\pmod8$ coefficientwise. Also
$P=(1+z)^2+16z(5z-1)$, so $\sqrt P\equiv1+z\pmod8$:
the $j$th nonconstant binomial coefficient in $(1+16t)^{1/2}$
has valuation $3j-v(j!)\ge3$, and $t=z(5z-1)/(1+z)^2$ is integral.
Thus $S,S^{-1}$ are integral and
\[
 S^{-1}\equiv (1-3z)/(1+z)\pmod8,\qquad
 v([z^j]B)=2-v(j)\quad(j\ge1).
\]
Indeed every positive-degree coefficient of the last rational
function is $4$ or $-4$.

Work modulo $z^{h+1}$ and put $b=r-\ell(h)\ge1$. All coefficients
of $xB$ are divisible by $2^{b+2}$ in this truncation. For $t\ge2$,
the terms $(xB)^t/t!$ have valuations at least
$t(b+2)-(t-1)\ge2b+3$, using $v(t!)\le t-1$.
In particular $\exp(xB)\equiv1\pmod2$. Since $a_{x-1}/a_x$ is odd,
\[
 G_x\equiv(1-z)^{-2}(1+z)(1-z)\equiv1\pmod2.
\]
The right side of \eqref{eq:dyadic-shift-err} has zero constant
term and coefficients divisible by $2^{3r+1}$.
On the subspace of series with zero constant term, applying
$\mathcal D_x^{-1}=(\theta+x)^{-1}S^{-1}$ first multiplies by an
integral series and then divides the coefficient of degree $j$ by
$x+j$. For $1\le j\le h<2^r$ one has $v(x+j)=v(j)\le\ell(h)$.
Three inverse applications therefore give
\[
 F_x-\exp(xB)\in 2^{3b+1}\mathbb Z_2[z]/(z^{h+1}).
\]
Both $3b+1$ and $2b+3$ exceed $b+2$. Multiplication by $A$ now yields
\[
 [z^h](A_x-A)\equiv x\sum_{j=1}^h a_{h-j}[z^j]B
                         \pmod{2^{b+3}}.
\]
Each summand including $x$ has valuation $r+2-v(j)$. Only
$j=2^{\ell(h)}$ attains the minimum $b+2$, proving
\eqref{eq:dyadic-shift-single} after multiplication by the unit $a_x$.

\emph{Separation of the ratios.}
Apply \eqref{eq:dyadic-shift-single} at $(3x,3h)$ and $(x,h)$.
The respective valuations are $r+2-\ell(3h)$ and $r+2-\ell(h)$.
The first is strictly smaller since $3h\ge2^{\ell(h)+1}$.
On writing
\[
 R(x+h)-R(x)R(h)=
 \frac{(a_{3x+3h}-a_{3x}a_{3h})-R(x)R(h)(a_{x+h}-a_xa_h)}
      {a_{x+h}},
\]
all the multiplying or dividing factors are units. Hence the
difference has the first valuation. Replacing $R(x)$ by
$U_\infty(m)$ costs an error of valuation $3r+4$ by
Corollary~\ref{cor:dyadic-unique-height} and its proof. This is
strictly larger, proving \eqref{eq:dyadic-shift-ratio}.
If $R(x+h)=1$, the finite value $v(1-U_\infty(m)R(h))$ must equal
$r+2-\ell(3h)$, which determines $r$ uniquely.
\end{proof}

\begin{corollary}\label{cor:many-gaps}
Fix $s\ge2$, positive odd integers $m_1,\ldots,m_s$ and integers
$0=g_1<\cdots<g_s$. Write $h_i=\sum_{j=1}^i2^{g_j}m_j$.
Suppose $3h_i<2^{g_{i+1}}$ for $i<s$. Set
\[
 t_i=g_{i+1}+2-\ell(3h_i),\quad T=\min_{i<s}t_i,\quad
 c=\#\{i<s:t_i=T\},\quad Z=R(m_1)\prod_{j=2}^s U_\infty(m_j).
\]
Then $R(h_s)-Z\equiv c\,2^T\bmod 2^{T+1}$.
If all $m_j=1$ and the gaps $g_{i+1}-g_i$ are at least two,
then $T$ is one plus the minimum gap. For odd $c$ and
$T\ne4+v(s-1)$ one obtains
\[
 v(D(h_s))=\min\{T,4+v(s-1)\}.
\]
\end{corollary}
\begin{proof}
Expand $R(h_s)-Z$ as the sum over $i<s$ of
\[
 \bigl(R(h_{i+1})-U_\infty(m_{i+1})R(h_i)\bigr)
           \prod_{j=i+2}^s U_\infty(m_j).
\]
Theorem~\ref{thm:dyadic-shift} gives valuation $t_i$ for each term.
Every term of minimum valuation gives the residue $2^T$ modulo
$2^{T+1}$. For single ones, the geometric sum gives
$2^{g_i}\le h_i<(4/3)2^{g_i}$. Thus $\ell(3h_i)=g_i+1$ and the
separation assumption holds. Now $Z=U_\infty(1)^{s-1}$ and
$v(Z-1)=4+v(s-1)$ by the power formula. If $c$ is odd, $R(h_s)-Z$
has valuation $T$. Taking the sum with $Z-1$ proves the last claim.
\end{proof}

\begin{corollary}\label{cor:two-blocks}
Let $m,h$ be positive odd integers below $2^{15}$. For any
$i\ge0$ and $g\ge38+\ell(3h)$ one has
\[
 D\big(2^i(2^g m+h)\big)\ne0 .
\]
In particular $g\ge54$ always suffices.
\end{corollary}
\begin{proof}
Use \eqref{eq:dyadic-shift-ratio} with upper block $m$, exponent
$i+g$ and lower block $2^i h$. The valuation of the error is
$g+2-\ell(3h)\ge40$, so a zero requires
\[
 U_{12}(m)\equiv U_{\min(i,12)}(h)^{-1}\pmod{2^{40}} .
\]
Indeed $3\cdot12+4=40$, so a height at least twelve and the limit
are interchangeable to this precision by \eqref{eq:dyadic-general-ratio}.
The two sets in this congruence are disjoint for each of the thirteen
possible lower heights. The finite calculation in \texttt{two\_blocks.cpp}
uses the ratio recurrence through $3(2^{15}-1)2^{12}=402640896$,
retaining at least $44$ correct bits. For each odd $u<2^{15}$ and
$0\le j\le12$ keep the entries at $2^ju$ and $3\cdot2^ju$.
Sort the $16384$ quotients at height twelve modulo $2^{40}$.
For each $j$, search this list for each of the $16384$ inverse
quotients at height $j$. All thirteen match counts are zero.
Finally $3h<2^{17}$ gives $\ell(3h)\le16$.
\end{proof}

\subsection{An exact determinant for neighbouring coefficients}
\label{sec:adjacent-dyadic}
The separation of neighbouring coefficient pairs admits a formula
even for two odd dilation factors in the same class modulo four.
\begin{theorem}\label{thm:adjacent-dyadic}
If $N,M$ are distinct positive integers with $v(N)=v(M)=h$, then
\[
 v\big(a_Na_{M-1}-a_Ma_{N-1}\big)=2+v(N-M)-h.
\]
In particular the determinant at $N=3n$, $M=n$ has valuation three
for every $n\ge1$. Thus any solution of $a_{3n}=a_n$ necessarily
satisfies $v(a_{3n-1}-a_{n-1})=3$.
\end{theorem}
\begin{proof}
All $a_k$ are odd, so the valuation in the statement is
$v(r_N-r_M)$, with $r_k=a_k/a_{k-1}$. Write $N=2^h u$,
$M=2^h w$ with $u,w$ odd, and set $t=v(u-w)\ge1$.
By \eqref{eq:dyadic-dwork} the quotient
$J_k=a_k/a_{\lfloor k/2\rfloor}$ at nonnegative $k$ depends modulo
$2^s$ only on $k\bmod 2^s$. For odd $k$ we have
$r_k=J_k/J_{k-1}$, and for even positive $k$ we have
$r_k=r_{k/2}J_k/J_{k-1}$. Induction on $h$ therefore gives
\begin{equation}\label{eq:adjacent-coarse}
 v(r_N-r_M)\ge t .
\end{equation}
In passing from $h$ to $h+1$ the two multipliers $J_{2N}/J_{2N-1}$
and $J_{2M}/J_{2M-1}$ agree modulo $2^{h+t+1}$. For $h\ge2$ this
is enough to propagate the exact valuation $t+2$ to $h+1$.
It remains to treat $0\le h\le2$.

For $h+t<10$, \eqref{eq:adjacent-coarse} permits reducing $u,w$
modulo $2^{t+3}$ before testing the assertion. For each odd
representative $u$ the possible $w$ are
$u+i2^t\bmod 2^{t+3}$ for $i=1,3,5,7$. The largest index is
less than $2^{h+t+3}\le4096$.

For the unbounded range $h+t\ge10$ assume $M>N$ and put $q=M-N$.
Define $g(0)=0$, $g(k)=k^3/r_k$ for $k\ge1$, and
$D_k^*=(g(k+q)-g(k))/q$ for $k\ge0$. One has
\[
 v(D_k^*)\ge 2\min\{v(k),v(k+q)\}.
\]
Indeed for unequal valuations $v(q)$ is their minimum and the
numerator has three times this valuation. For equal valuations $b$,
expand the difference of $k^3/r_k$ at the two indices. The cubic
difference divided by $q$ is divisible by $2^{2b}$, and the other
term has valuation at least $3b+(v(q)-b)-v(q)=2b$ by
\eqref{eq:adjacent-coarse} and oddness of the ratios.
In particular $D_k^*\equiv0\pmod{128}$ whenever $16\mid k$.

Put $c(x)=(2x+1)(7x(x+1)+3)$,
$\ell_k=((k+q)^3-k^3)/q$ and
$w_k=(c(k+q-1)-c(k-1))/q$. The recurrence gives
$k^3r_k=c(k-1)-81g(k-1)$, also at $k=1$.
Subtracting this identity at $k$ from the one at $k+q$ gives
\begin{align*}
 (k+q)^3(r_{k+q}-r_k)/q&=w_k-81D_{k-1}^*-r_k\ell_k,\\
 D_k^*&=\ell_k(1/r_{k+q}+1/r_k)
          -(w_k-81D_{k-1}^*)/(r_kr_{k+q}).
\end{align*}
The second line follows by substituting the first into the
difference of the two quotients defining $g$.
Starting just after the last multiple of sixteen before $N$, use the
second line modulo $128$. At each step $v(k)\le3$, so
$r_{k+q}\equiv r_k\pmod{128}$ by \eqref{eq:adjacent-coarse}.
The same bound determines $r_k$ from $k\bmod1024$.
Also $\ell_k\equiv3k^2$ and
$w_k\equiv42(k-1)^2+42(k-1)+13\pmod{128}$ since $1024\mid q$.
Thus it suffices to run the following tests over one complete block
of $1024$ consecutive residues.
At each multiple of sixteen set $D_k^*=0$ modulo $128$.
At each intervening index compute the second line, and whenever
$h=v(k)\le2$ check that
\[
 w_k-81D_{k-1}^*-r_k\ell_k\equiv 2^{2h+2}\pmod {2^{2h+3}}.
\]
At $k=N$ the first line then gives
$v(r_M-r_N)=v(q)+2h+2-3h=t+2$.

The two calculations are performed in \texttt{consecutive.py}.
It first computes the integers through $a_{4095}$ from
\eqref{d:eq:Adelta-rec}, checking every division, and forms ratios
modulo $4096$. The counts below are the numbers of tests with the
indicated valuation. There are no failed tests.
\[
\begin{array}{c|rrr}
 h&0&1&2\\ \hline
 h+t<10&16352&8160&4064\\
 h+t\ge10\text{ (residue tests)}&512&256&128
\end{array}
\]
This finishes the induction. For $N=3n$, $M=n$ we have $t=1$,
and if the coefficients agree their common odd value factors out
of the determinant.
\end{proof}

\subsection{A zero exclusion by weight and by number of runs}
\begin{lemma}\label{lem:run-cap}
Let $k\ge5$ and $n=2^i m$ with $m$ positive and odd. Read the
binary digits of $m$ from least to most significant. Replace the
length $d$ of each maximal run of equal digits, of either kind,
by $\min(d,k+1)$, obtaining the odd integer $m'$. Set
$i'=\min(i,\lceil(k-4)/3\rceil)$. Then
\[
 \frac{a_{3n}}{a_n}\equiv
 \frac{a_{3\cdot2^{i'}m'}}{a_{2^{i'}m'}}\pmod{2^k}.
\]
\end{lemma}
\begin{proof}
First consider any positive integer $N$. Write $e_j=e_j(N)$ for
its bit in position $j\ge0$, padding by zeros above the leading bit.
Let $e_{-1}=0$. The bit $f_j$ of $3N=N+2N$ and the incoming carry
$c_j$ satisfy
\[
 c_0=0,\qquad f_j+2c_{j+1}=e_j+e_{j-1}+c_j,\qquad
 f_j,c_{j+1}\in\{0,1\}.
\]
Suppose positions $s,\ldots,p-1$ are all equal to $b\in\{0,1\}$,
where $s\ge0$ and $p-s\ge k+1$. For $s+1\le j<p$,
the sum on the right is $2b+c_j$, so $c_{j+1}=b$ and $f_j=c_j$.
In particular $c_p=b$, and $f_j=b$ for $s+2\le j<p$.

Insert one bit $b$ just before position $p$ in the order of
increasing positions, shifting the old bits at $p,p+1,\ldots$
up by one place. Call the new integer $N'$. In the addition for
$3N'$ all output bits below $p$ and the carry into $p$ are unchanged.
At $p$ the sum is $3b$, giving output $b$ and carry $b=c_p$.
At $p+1$ the inputs are the old $e_p,e_{p-1},c_p$, so from then on
the old addition is reproduced one place higher by induction.
Thus exactly the same insertion takes $3N$ to $3N'$. This also
holds for $s=0$ and for $p$ just beyond the leading bit of $N$,
because the addition starts with the specified zero carry and
continues through the padded zeros.

In both original words the $k-1$ positions immediately before $p$
are equal to $b$, since $p-(k-1)\ge s+2$. In the product of the
$C_k$ factors from the proof of Theorem~\ref{thm:dyadic-repeat},
the windows starting below $p-k+1$ are unchanged. The new window
starting at $p-k+1$ consists of $k$ copies of $b$. Every later
window starting at $j$ agrees with the old window starting at
$j-1$, using the constant suffix before the insertion for any part
of the window below $p$. Consequently
\[
 a_{N'}\equiv C_k\big(b(2^k-1)\big)a_N,\qquad
 a_{3N'}\equiv C_k\big(b(2^k-1)\big)a_{3N}\pmod{2^k}.
\]
The common factor is odd and cancels. Reversing these insertions
one at a time shortens every run longer than $k+1$ to length $k+1$
without changing the ratio modulo $2^k$.

Finally, for fixed odd part $m'$, if $i>i'$ then
$v(U_i(m')-U_{i'}(m'))=3i'+4\ge k$ by
\eqref{eq:dyadic-general-ratio}. This permits the stated shorter
bound for the initial zeros and proves the lemma.
\end{proof}

\begin{theorem}\label{thm:six-ones}
If $n>1$ and $a_{3n}=a_n$, then its binary expansion contains at
least seven ones and at least four maximal runs of ones.
\end{theorem}
\begin{proof}
We give the finite reductions, their complete bounds and the small
residual list requiring a second precision. Write $n=2^i m$ with
$m$ odd. At precision $k=25$ the allowed representative heights
are $0,\ldots,7$. A height or length at its truncation bound
represents all larger values as well. We call a representative
\emph{unbounded} when at least one parameter is at such a bound.

For a fixed number $w$ of ones we may replace each distance between
consecutive ones by its minimum with $k$. To see this, at a distance
$g\ge k$ split the word as $2^{L+g}u+h$, where $L=\ell(h)$ and
$u$ is odd. Then $\ell(3h)\le L+2$, and
\eqref{eq:dyadic-shift-ratio} gives
\[
 R(2^{L+g}u+h)\equiv U_\infty(u)R(h)\pmod{2^k}.
\]
This also holds at $g=k$. Shortening one distance leaves the others
unchanged. We can then truncate the initial height by
\eqref{eq:dyadic-general-ratio}. For $w=1$ the odd part is one,
covered by Corollary~\ref{cor:oddparts}. For $2\le w\le6$ we
enumerate $8\cdot25^{w-1}$ representatives. For a fixed number $b$
of runs of ones we instead use Lemma~\ref{lem:run-cap}. The odd
part starts and ends in one, giving $2b-1$ alternating positive
lengths and $8\cdot26^{2b-1}$ representatives. The two enumerations
may overlap. The table counts them separately.
\[
\begin{array}{c|r|r|r}
 \text{parameter}&\text{representatives}&
  D(n)\equiv0\bmod 2^{25}&\text{unbounded among these}\\ \hline
 w=2&200&0&0\\
 w=3&5000&0&0\\
 w=4&125000&0&0\\
 w=5&3125000&0&0\\
 w=6&78125000&3&0\\ \hline
 b=1&208&1&0\\
 b=2&140608&0&0\\
 b=3&95051008&14&3
\end{array}
\]
Here is an explicit algorithm for the calculation in
\texttt{weights.cpp}. Compute $a_j\bmod 2^k$ for $0\le j<2^k$
by the quotient recurrence of Section~\ref{sec:dyadic-all}.
In decreasing order of $j$ replace each entry by its quotient by
the entry at $\lfloor j/2\rfloor$, keeping $C_k(0)=1$. This gives
the window table $C_k$ from Theorem~\ref{thm:dyadic-repeat}.
For each odd representative $m$ construct two products, starting
at one and taking the following updates for $x=m$ and $x=3m$:
multiply by $C_k(x\bmod2^k)$ and set $x=\lfloor x/2\rfloor$
until $x=0$. For each next height $i$ multiply the previous two
products by $C_k(2^im\bmod2^k)$ and $C_k(3\cdot2^im\bmod2^k)$,
respectively. Indeed all the older windows shift one place up.
Compare the products modulo $2^k$. The longest run representative
before tripling has $130$ bits. Three $64$-bit limbs suffice, and
only the low $k$ bits are needed for each further height update.

All bounded representatives are below $2^{137}$ and are covered
by Theorem~\ref{thm:uniform-cubic-certificate}. A bounded
representative corresponds to a single integer, so this includes
the one true equality at $n=1$. The three remaining families,
writing the alternating lengths from low to high, are
\[
 \begin{array}{c|c|c}
 & i & \text{lengths of the odd part}\\\hline
 A&0&(13,1,5,19,j),\ j\ge26\\
 B&0&(13,1,5,j,19),\ j\ge26\\
 C&i\ge7&(13,3,15,5,1)
 \end{array}
\]
Apply Lemma~\ref{lem:run-cap} at precision $29$. Now $j$ may be
truncated to $30$ and $i$ to $9$. For the thirteen resulting
representatives the following entries are $D(n)/2^{25}\bmod16$.
\[
 \begin{array}{c|rrrrr}
 j&26&27&28&29&30\\\hline
 A&7&3&11&11&11\\
 B&13&9&1&1&1
 \end{array}
 \qquad
 \begin{array}{c|rrr}
 i&7&8&9\\\hline
 C&12&5&13
 \end{array}
\]
For precision $29$ the file \texttt{refine.cpp} records just the
$391$ indices required by the window products and their half-indices.
In family $A$ or $B$ the common low part is
$2^{13}-1+2^{14}(2^5-1)$. Add $2^{38}(2^j-1)$ for $A$ and
$2^{19+j}(2^{19}-1)$ for $B$. In $C$ the odd part is
$70866903039$. The largest window index is $2^{29}-1$, so the
quotient calculation has at least $44$ correct bits throughout.
The nonzero entries exclude all thirteen residue classes, including
the last column of each table which covers the infinite tail.
\end{proof}

\subsection{Refining the gap classes for seven ones}

\begin{theorem}\label{thm:seven-ones}
If $n>1$ and $a_{3n}=a_n$, then the binary expansion of $n$
contains at least eight ones and at least four maximal runs of ones.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:six-ones} leaves the case of exactly seven ones
to be excluded for the stronger weight bound. Parameterize it by
\[
 n=2^i m,\qquad m=\sum_{j=0}^6 2^{s_j},\qquad
 s_0=0,\qquad s_j=\sum_{\nu=1}^j g_\nu\quad(1\le j\le6),
\]
where $i\ge0$ and $g_1,\ldots,g_6\ge1$. Thus $g_j$ is the
difference between successive bit positions, including when the
two ones are adjacent. For $k\ge6$ set
\[
 H_k=\left\lceil\frac{k-4}{3}\right\rceil,\qquad
 T_k(i,g_1,\ldots,g_6)
 =\big(\min(i,H_k),\min(g_1,k),\ldots,\min(g_6,k)\big).
\]
Write $n_k$ for the integer constructed from this last tuple.
By the truncation argument of Theorem~\ref{thm:six-ones},
\[
 R(n)\equiv R(n_k)\pmod{2^k}.
\]
Both $a_n$ and $a_{n_k}$ are odd. Multiplying $R(n)-1$ by $a_n$
and $R(n_k)-1$ by $a_{n_k}$ therefore gives the equivalence
\[
 2^k\mid D(n)\quad\Longleftrightarrow\quad 2^k\mid D(n_k).
\]
Only this divisibility test is transferred between representatives.

For each coordinate with bound $b$ the value $t<b$ represents
the singleton $\{t\}$, whereas $t=b$ represents $[b,\infty)\cap
\mathbb Z$. When the new bound is $b'\ge b$ only the latter class
splits. Its disjoint parts are
\[
 \{b\},\{b+1\},\ldots,\{b'-1\},\quad [b',\infty)\cap\mathbb Z .
\]
If $b'=b$ there are no singleton parts. Taking Cartesian products
gives each child of a retained tuple exactly once. Start at $k=6$
with $(H_6+1)6^6=93312$ tuples. Discard every tuple that fails the
divisibility test. A tuple with all coordinates strictly below
their bounds represents a single integer, and for $k\le28$ this
integer satisfies
\[
 1<n\le 2^{i+s_6+1}-1<2^{8+6\cdot28+1}<10^{10000000}.
\]
Theorem~\ref{thm:uniform-cubic-certificate} excludes it. Thus
only unbounded tuples passing the test require refinement. Since
$2^k$ divides $2^{k+2}$, a failed test never needs to be repeated.
Induction now shows that at each new precision all possible
solutions are still represented.

Here are the subdivision counts. In the last two columns we count
only tuples passing the test. The penultimate column counts singleton tuples
discarded by the finite exclusion theorem and the last counts
unbounded tuples retained for subdivision.
\[
\begin{array}{r|r|r|r|r}
 k&H_k&\text{tested}&\text{singletons}&\text{unbounded}\\\hline
   6&1&93312&1981&9819\\
   8&2&99482&6987&17568\\
  10&2&80666&6284&13887\\
  12&3&65625&7198&9101\\
  14&4&35368&4488&4322\\
  16&4&12902&1532&1636\\
  18&5&5287&738&599\\
  20&6&1902&291&188\\
  22&6&496&70&49\\
  24&7&141&24&13\\
  26&8&33&3&4\\
  28&8&8&1&2
\end{array}
\]
The program \texttt{seven.cpp} evaluates the two products for $n_k$
and $3n_k$ using the $C_k$ table of Theorem~\ref{thm:dyadic-repeat}.
In detail, for a word $N$ put $z_j(N)=\lfloor N/2^j\rfloor\bmod 2^k$.
Start $P_0(N)=1$ and set
\[
 P_{j+1}(N)=P_j(N)\, C_k(z_j(N))\pmod{2^k}.
\]
For $J=i+s_6+3$ using the representative coordinates,
$3n_k<2^J$, so the test is $P_J(3n_k)=P_J(n_k)$ modulo $2^k$.
The maximum of $J$ is $179$, below the $192$ bits used.

At $k=28$ both remaining tuples have $i\ge8$, with fixed gaps
as follows. For $k=32$ we have $H_{32}=10$, so each row gives
three representatives. The entries on the right are
$D(2^i m)/2^{28}\bmod 16$ for the indicated representative heights.
\[
\begin{array}{c|rrr}
 (g_1,\ldots,g_6)&i=8&i=9&i=10\\\hline
 (4,5,7,1,23,1)&0&15&7\\
 (7,17,3,3,5,3)&13&12&4
\end{array}
\]
To reproduce this calculation, form the set of $z_j(N)$ and
$\lfloor z_j(N)/2\rfloor$ over these six integers and their
triples, for $0\le j\le\ell(N)$, adjoining zero. There are $213$
indices, the largest being $3674210691$. The program
\texttt{seven\_end.cpp} computes through this largest index by the
quotient recurrence, keeping $a_t\bmod 2^{32}$ at just these indices.
For any $t<2^{32}$ with $t>0$ we have $v(t)\le31$.
The precision invariant in Section~\ref{sec:dyadic-all}
therefore leaves at least $128-3\cdot31=35$ correct bits in each
quotient and in their product. The implementation first inverts
an odd $u$ by five Newton steps from $u$ modulo $2^{64}$.
Since $3\cdot 2^5\ge64$, one more step modulo $2^{128}$ doubles
the available precision to $128$ bits. Dividing each retained
$a_t$ by $a_{\lfloor t/2\rfloor}$ gives all the $C_{32}(t)$
needed for the displayed products.

The zero in the first row represents just the integer
\[
 2^8(1+2^4+2^9+2^{16}+2^{17}+2^{40}+2^{41})
 =844424980599040<2^{50}.
\]
Theorem~\ref{thm:uniform-cubic-certificate} excludes it. At height
eight the second row gives valuation $28$, since $13$ is odd.
For an independent check on the infinite tails, let $m_1,m_2$ be
the odd parts in the two rows, in order. Since $15$ is odd and
$12=4\cdot3$, the middle column gives
\[
 v(D(2^9m_1))=28,\qquad v(D(2^9m_2))=30 .
\]
By \eqref{eq:dyadic-all}, for $j>9$ and $t\in\{1,2\}$,
\[
 v\big(D(2^jm_t)-D(2^9m_t)\big)=3\cdot9+4=31 .
\]
Adding a term of valuation $31$ preserves each of the two smaller
valuations. Thus for every $j\ge9$ the valuations remain $28$ and
$30$, respectively, in agreement with the last column. This exhausts
the seven-one case.
\end{proof}

The lower bounds on weight and number of runs do not bound the
length of the binary expansion. Conjecture~\ref{conj:ternary-unique}
remains open for indices beyond the finite exclusion range that
satisfy all the restrictions above.

\section{A ternary restriction and the remaining phase condition}
\label{sec:residual}
All exclusions above are independent of the companion paper.
We now combine them with its fixed-height valuation theorem.
The following additional restriction concerns the power of three
dividing the index, independently of the length of its binary expansion.

\begin{corollary}\label{cor:ternary-filter}
Suppose $n>1$ and $D(n)=0$. Write $n=3^s m$ with $3\nmid m$.
Then
\[
 3^{3^s}<4m,\qquad 3^s+s<\log_3(4n).
\]
More precisely, for $s\ge1$ put $d=3^s$, $t=d/3$, and let
$b\in\{1,2\}$ be the residue of $m$ modulo three. Put
\[
 k_b=bt+1,\qquad L_1=d,\qquad L_2=2d-1-\mathbf1_{\{s=1\}},
 \qquad u_b\equiv\big(b\,k_b/3^{v_3(k_b)}\big)^{-1}\pmod3 ,
\]
where $v_3$ is the $3$-adic valuation and $u_b\in\{1,2\}$.
Then $3^{L_b}<4m$, and at least one of the following must hold:
\begin{align*}
 &4m\equiv b+u_b3^{L_b}\pmod{3^{L_b+1}},\\
 &4m\equiv j\pmod{3^{2jt}}\quad\text{for some }5\le j<4m,\quad
 3\nmid j,\quad4\nmid j .
\end{align*}
\end{corollary}
\begin{proof}
The first bound holds at $s=0$ since $3<4m$.
Assume $s\ge1$. In the second alternative $4m-j$ is positive
and divisible by $3^{2jt}$. Thus $4m>3^{2jt}$ and
$2jt\ge10t>2d\ge L_b$.
If the second alternative fails, $m$ is outside the exceptional set
of \cite[Theorem~5.5]{CompanionBinary}. Indeed $j=4m$ is forbidden,
and $j>4m$ gives $0<j-4m<3^{2jt}$. Set $e=v_3(4m-b)$,
$g_j=(4j)!/(j!)^4$ for $j\ge0$, $c=3s+2$. That theorem gives
\[
 v_3(D(n))=v_3(g_m)+c+\min(0,L_b-e)
 \qquad(e\ne L_b).
\]
This is finite and hence impossible. For $e=L_b$ write
$u=(4m-b)/3^{L_b}$. The remaining clause gives
\[
 0=\frac{D(n)}{(-1)^n g_n3^c}\equiv
 b-\frac{1}{(k_b/3^{v_3(k_b)})u}\pmod3.
\]
Both denominator factors on the right are units. Multiplication
gives $u\equiv u_b\pmod3$. This is the first alternative and implies
$4m=b+3^{L_b}u>3^{L_b}$ since $u\ge1$. In either case $L_b\ge d$.
Taking the logarithm to base three and using $m=n/3^s$ proves
the other inequality.
\end{proof}

\begin{corollary}\label{cor:window}
For any such solution take $q=6n+1$, $\xi=1/2+2\arcsin(1/3)/\pi$
and $\kappa=11\sqrt2/(16\pi)$. Some integer $p\equiv3n\pmod2$
satisfies
\[
 -\frac{7\kappa}{q^4}
 <\xi-\frac pq-\frac{\kappa}{q^2}
 <-\frac{6\kappa}{q^4}.
\]
After cancellation, $p/q$ is a convergent to $\xi$ from below.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:uniform-cubic-certificate} gives $n>10^{10000000}$.
As in Corollary~\ref{cor:512}, $l=3n$ satisfies
$|a_l|<9^l l^{-15/2}$. Formula~\eqref{eq:four-centered}, with
$p=2k+l$ as in its derivation, gives
\[
 \frac{q^4}{\kappa}
 \left(\xi-\frac pq-\frac{\kappa}{q^2}\right)
 =R+\frac S{q^2}+q^2e,\qquad
 \left|\frac S{q^2}+q^2e\right|<\frac{182}{q^2}+\frac{10^{17}}{q^3}.
\]
Here $-6.22<R<-6.20$ and $q>10^{30}$ makes the last bound less
than $0.01$. This gives both strict inequalities. For the reduced
fraction $P/Q=p/q$, $Q\le q$, so
$0<\xi-P/Q<\kappa/q^2<1/(2Q^2)$. Legendre's criterion applies
as in Section~\ref{sec:phase-convergents-R7}.
\end{proof}

Thus it would suffice to exclude the displayed interval at the
remaining indices. An estimate for $|\xi-p/q|$ alone at a scale
smaller than $q^{-2}$ need not do so, because the interval is
centered to first order at the nonzero displacement $\kappa/q^2$.
Neither the spacing theorem nor the ternary restriction excludes a
single isolated solution beyond the range of the certificate.

\subsection{Restrictions at large primes from Lucas congruences}
\label{sec:lucas}
The preceding restrictions come from the size of $a_{3n}$ and from
the primes two and three. Every other prime also restricts a solution,
through the digits of its index in that base. The resulting conditions
involve the primes close to the index, and they are independent of
the phase estimates except for the range of the finite exclusion.

\begin{lemma}\label{lem:size-eleven}
For every $n\ge0$ one has $|a_n|\le\frac{22}{5}\,11^n$.
\end{lemma}
\begin{proof}
Use the factorization $A(z)=(1-3z)^{-1}H(u(z))$ from the proof of
Theorem~\ref{thm:phase-convergents-R7}. On $|z|\le1/11$ we have
$|1-3z|\ge8/11$ and therefore
$|u(z)|\le256\cdot11^{-3}(11/8)^4=11/16$. The coefficients
$(4k)!/((k!)^4256^k)$ of $H$ are at most one, since a multinomial
coefficient of $4k$ objects in four classes is at most $4^{4k}$.
Replacing every term of the double series by its absolute value gives
the convergent majorant $(1-3|z|)^{-1}\sum_k(256|z|^3(1-3|z|)^{-4})^k$,
so the rearrangement is legitimate on this closed disc and
\[
 |A(z)|\le\frac{11}{8}\cdot\frac1{1-11/16}=\frac{22}{5}
 \qquad(|z|=1/11).
\]
Cauchy's estimate on this circle gives the assertion.
\end{proof}

\begin{proposition}\label{prop:lucas}
Let $p$ be a prime and let $N=cp+e$ with integers $c\ge0$ and
$0\le e<p/3$. If $a_{3N}=a_N$, then
\begin{equation}\label{eq:lucas-two-digits}
 a_{3c}\,a_{3e}\equiv a_c\,a_e\pmod p .
\end{equation}
In particular, let $p>3$ and put $D(0)=0$. If $3N/4<p\le N$, then
$p\mid D(N-p)$. If $N=cp$ or $N=cp+1$ with $c\ge1$, then $p\mid D(c)$.
\end{proposition}
\begin{proof}
The hypothesis of \cite[Eq.~(3)]{MVdyadic} verified in
Section~\ref{sec:dyadic-all} concerns only the Newton polytope of the
Laurent polynomial, so the congruence holds at every prime: for
$t,b\ge0$ and $k\ge1$,
\[
 a_{t+bp^k}a_{\lfloor t/p\rfloor}\equiv
 a_ta_{\lfloor t/p\rfloor+bp^{k-1}}\pmod{p^k}.
\]
For $k=1$ and $0\le t<p$ this is the Lucas congruence
$a_{t+bp}\equiv a_ta_b\pmod p$, because $a_0=1$. Apply it with
$(t,b)=(e,c)$ and, since $3e<p$, with $(t,b)=(3e,3c)$. The two left
sides are $a_N$ and $a_{3N}$, which proves
\eqref{eq:lucas-two-digits}.

If $3N/4<p\le N$, take $c=1$ and $e=N-p$. Then $e<N/4<p/3$ and
$a_3=a_1=3$, so \eqref{eq:lucas-two-digits} reads $3D(e)\equiv0$.
For $N=cp$ take $e=0$ and use $a_0=1$. For $N=cp+1$ take $e=1$,
which is admissible because $p>3$, and use $a_3=a_1=3$ again.
In the first and third cases the factor three is invertible.
\end{proof}

\begin{corollary}\label{cor:lucas-gaps}
Let $N>1$ satisfy $a_{3N}=a_N$. Then the following hold.
\begin{enumerate}
\item None of the integers $N-e$ with $2\le e\le3\cdot10^6$ is prime.
\item For every integer $2\le c\le3\cdot10^6$, neither $N$ nor $N-1$
is the product of $c$ and a prime.
\item For all integers $2\le c,e\le2\cdot10^5$, the integer $N-e$
is not the product of $c$ and a prime.
\end{enumerate}
\end{corollary}
\begin{proof}
Theorem~\ref{thm:uniform-cubic-certificate} gives $N>10^{10000000}$
and $D(n)\ne0$ for $2\le n\le10^{10000000}$. For $2\le n\le3\cdot10^6$,
Lemma~\ref{lem:size-eleven} gives
\[
 0<|D(n)|\le\tfrac{22}{5}\bigl(11^{3n}+11^n\bigr)<5\cdot11^{9\cdot10^6}
 <10^{9400000},
\]
because $9\cdot10^6\log_{10}11<9372535$.

Suppose that $p=N-e$ is prime with $2\le e\le3\cdot10^6$. Then
$3N/4<p\le N$, and Proposition~\ref{prop:lucas} gives $p\mid D(e)$.
This contradicts $0<|D(e)|<10^{9400000}<p$. Suppose next that $N$ or
$N-1$ equals $cp$ with $p$ prime and $2\le c\le3\cdot10^6$. Then
$p>10^{9999990}$ and $p\mid D(c)$ by the same proposition, which is
impossible for the same reason.

Finally let $N-e=cp$ with $p$ prime and $2\le c,e\le2\cdot10^5$.
Then $p>10^{9999990}>3e$, so \eqref{eq:lucas-two-digits} holds.
An exact evaluation of the recurrence \eqref{d:eq:Adelta-rec} through
the index $6\cdot10^5$ shows that $|a_{3n}|>|a_n|$ for $2\le n<20$
and that $|a_{3n}|>\frac{22}{5}\,11^n$ for $20\le n\le2\cdot10^5$,
with a margin of more than one hundred binary digits. By
Lemma~\ref{lem:size-eleven} the second inequality gives
$|a_{3n}|>|a_n|$ on that range as well. Hence
$|a_{3c}a_{3e}|>|a_ca_e|$, and the integer
$a_{3c}a_{3e}-a_ca_e$ is nonzero. Its absolute value is at most
$2(22/5)^2\,11^{3(c+e)}<39\cdot11^{1200000}<p$, contradicting
\eqref{eq:lucas-two-digits}.
\end{proof}

In particular, for a further solution $N$ all integers from
$N-3\cdot10^6$ to $N-2$ are composite, and each of $N$ and $N-1$ is
either prime or has all its prime factors below one part in three
million of its size. For $8\le N<2000$ the first assertion of
Proposition~\ref{prop:lucas} alone already excludes all but seven
values of $N$. For the remaining candidates the same test is not
available beyond Corollary~\ref{cor:lucas-gaps}: for a prime $p$
farther from $N$ it involves $D(N-p)$ at an index outside the range
of exact computation. Each prime
$p\le3N$ contributes one congruence of the type
\eqref{eq:lucas-two-digits} on the digits of $N$ and $3N$ in base
$p$. We do not know how to combine these conditions, for different
primes, into a proof of Conjecture~\ref{conj:ternary-unique}.

\section*{Code and reproducibility}
The programs and the recorded outputs are deposited at Zenodo,
\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The files of this article are in the directory \texttt{ternary\_equality/} of that
archive, and the paths below are relative to it.

The finite part of Theorem~\ref{thm:uniform-cubic-certificate}
uses \texttt{endpoints.py} and \texttt{fast.cpp} for the large
interval and \texttt{verify\_delta.cpp} for the first ten million
indices. The supplement includes the exact commands, the precision
runs, and the checksum of the modular recurrence. The independent check \texttt{critical.cpp}
uses the full integer product $B g^2 Q_j(Q_jA-P_jS)$ divided by $S$
at the closest retained row and at $j=1480320$, $g=1$. At the latter
row the floor is $309483729792821$ and $Q_j\equiv2\bmod4$.
This row illustrates why the parity check matters. Its distance
to $\kappa$ before scaling by $B$ lies between $3.88\cdot10^{-9}$
and $3.90\cdot10^{-9}$, but it cannot correspond to $q=2l+1$.
The file \texttt{verify\_phase\_coefficients.py} checks the rational arithmetic
of the determinant argument in $\mathbb Q(\sqrt{-2})$.

The program \texttt{verify\_four\_point.py} checks the fifth-order
centered expansion and the rational determinant bounds.
The finite identities and starting heights in
Section~\ref{sec:dyadic-all} are reproduced by
\texttt{mark.py}, \texttt{face.cpp} and \texttt{base.cpp}.
The separate program \texttt{odd\_parts.cpp} gives the counts in
Corollary~\ref{cor:oddparts}. The program
\texttt{verify\_dig\_families.py} checks the binary examples and the
table of admissible weights. The checks for arbitrary shifts are in
\texttt{verify\_shifted.py}. The finite parts of the two-block,
adjacent-coefficient and binary weight arguments are in
\texttt{two\_blocks.cpp}, \texttt{consecutive.py},
\texttt{weights.cpp} and \texttt{refine.cpp}.
The two stages of Theorem~\ref{thm:seven-ones} use
\texttt{seven.cpp} and \texttt{seven\_end.cpp}, respectively.
All these programs, the quotient
prefix and the expected outputs are included in the supplement.

The directory \texttt{independent/} contains a second implementation
written for the revision of December 2026 without reference to the
programs above. The script \texttt{cfcert.py} recomputes
$\lfloor\xi S\rfloor$ with ball arithmetic and expands the continued
fraction exactly by Lehmer blocks with two bounding fractions, and
\texttt{cfscan.c} repeats the scan of the convergents. For the three rows
of the table in the proof of Theorem~\ref{thm:uniform-cubic-certificate}
the counts agree exactly. The smallest distances, $10172537532.8$,
$117993092.9$ and $79250554.6$ in units of $10^{-15}$, exceed the
certified lower bounds by less than fourteen units, as the directed
rounding allows, and the last one occurs at the same index $j=10452514$
with $g=1$. All $19\,406\,713$ partial quotients of the supplied prefix
agree. The script \texttt{exact\_checks.py} derives the coefficients of
the phase expansion again in $\mathbb Q(\sqrt{-2})$ and tests the
statements of Section~\ref{sec:dyadic-all} through the index $24600$. The
program \texttt{ivc\_checks.c} compares $a_{3n}$ and $a_n$ for $n\le10^7$
modulo the prime $2^{61}-1$ and repeats the table of starting heights. The
script \texttt{lucas\_restrictions.py} performs the exact comparison used
in Corollary~\ref{cor:lucas-gaps}. The program \texttt{ivc\_oddparts.c}
reproduces the table over the $524\,288$ odd parts and the single class
at $m=221921$ in the proof of Corollary~\ref{cor:oddparts}. The program
\texttt{ivc\_ones.c} reproduces every table in the proofs of
Theorems~\ref{thm:six-ones} and~\ref{thm:seven-ones}. The program
\texttt{ivc\_dyadic.c} tabulates $a_n$ modulo $2^{64}$ for $n<2^{29}$ and
tests Theorems~\ref{thm:dyadic-repeat} and~\ref{thm:dyadic-shift},
Corollaries~\ref{cor:dyadic-weight-sieve}, \ref{cor:many-gaps}
and~\ref{cor:two-blocks} and Lemma~\ref{lem:run-cap} on these values,
without the window products. No discrepancy occurs.

Two independent tests are included in the \texttt{GPU/} directory.
The first evaluates $D(n)$ modulo $2147483647$ through $20\,000\,000$
by products of recurrence matrices and compares the residue stream
with a serial recurrence. The second evaluates the factorial sum
modulo $2^{64}$ at $2785$ indices through $3145728$ and checks
$2832$ doubling congruences and $1544$ ratio comparisons. Its results
match a separate calculation by ratios. The proofs use the explicit
finite checks specified above and do not depend on CUDA.

A further run in \texttt{supplemental\_gpu/} compares
$D(n)\bmod 2147483647$ for $1\le n\le50\,000\,000$.
The GPU and CPU computations give the same digest for the ordered
residue stream. The only zero residue occurs at $n=1$. This checks
a finite initial interval independently of the phase estimates.

\section*{Provenance statement}
AI assistance was used to develop and revise mathematical arguments,
write verification programs and edit the exposition. ChatGPT and Codex
assisted with the original development. Claude assisted with an
independent verification pass in December 2026, with the second
implementation of the finite checks and with
Section~\ref{sec:lucas}. The accompanying
files specify the finite tests and their outputs. These checks do
not constitute a formal verification of the analytical arguments
or a proof of Conjecture~\ref{conj:ternary-unique}.

\end{document}